\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\else
  \AtBeginDocument{}
\fi
\documentclass[11pt,letterpaper]{article}
\ifdefined\XeTeXversion\else
  \usepackage{cmap}
\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=1.0in,bottom=1.12in,left=1.0in,right=1.0in,footskip=30pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{fancyhdr}
\usepackage{titlesec}
\usepackage{needspace}
\usepackage{tikz}
\usepackage[hidelinks,
  pdftitle={},
  pdfauthor={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\setlist[itemize]{leftmargin=2em,itemsep=0.22em,topsep=0.32em}
\setlist[enumerate]{leftmargin=2.25em,itemsep=0.22em,topsep=0.32em}

\fancypagestyle{plain}{
  \fancyhf{}
  \fancyfoot[C]{\footnotesize\thepage}
  
}

\titleformat{\section}{\needspace{7\baselineskip}\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}{\needspace{5\baselineskip}\normalsize\bfseries}{\thesubsection}{0.5em}{}
\titlespacing*{\section}{0pt}{1.35em}{0.55em}
\titlespacing*{\subsection}{0pt}{1.0em}{0.35em}

\numberwithin{equation}{section}
\date{}

\theoremstyle{plain}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Open Problem}

\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\1}{\mathbf{1}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Vol}{\operatorname{Vol}}
\newcommand{\Ev}{\operatorname{Ev}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Dir}{\mathrm{Dir}}
\newcommand{\Beta}{\mathrm{Beta}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\MinCut}{\operatorname{MinCut}}
\newcommand{\Rows}{\operatorname{Rows}}

\newcommand{\us}{\_\allowbreak}

\begin{document}
\thispagestyle{plain}

\begin{center}
  {\Large\bfseries Eighty-Six Derivatives to Cross One-Third:\\[0.25em]
  Half-Rate Capacity and Sharp Transfer on Prime Cycles\par}
  \vspace{0.85em}
  {\normalsize Jonas Hertner\par}
  \vspace{0.18em}
  {\small Independent Researcher\par}
  \vspace{0.10em}
  {\small\texttt{jonashertner@pm.me}\par}
  \vspace{0.20em}
  {\small Code and verification artifacts: \href{https://github.com/jonashertner/eighty-six-derivatives}{github.com/jonashertner/eighty-six-derivatives}\par}
\end{center}
\vspace{0.45em}

\begin{abstract}
\noindent Interactive oracle proofs of proximity and hash-based succinct arguments rely on proving correlated agreement for Reed-Solomon codes beyond the Johnson bound. On a prime multiplicative subgroup $\mu_p$ ($p \ge 5$) inside a field $F$, this question reduces to a sharp extremal problem: if a nonconstant rational function $f \in F(X)$ of degree $D \ge 1$ takes values in $\{0, 1, -1\}$ on $n = p - b$ points of~$\mu_p$, degree counting yields only $D \ge n/3$, whereas Pad\'e interpolation achieves $D + b \le (p - 1)/2$ for every word on~$\mu_p$. We determine the exact threshold in characteristic zero, transfer it sharply to large split prime fields, and establish the differential order needed by projective hidden-derivative interpolation to cross rate~$1/3$.

Over the complex numbers, we prove that the true threshold sits at half the cycle. For every Borel probability measure $\nu$ on the unit circle with maximal atom mass $p_{\max}(\nu)$, the spectral measure of the associated ergodic Hankel operator on $\ell^2(\Z)$ places mass $\max(p_{\max}(\nu) - 1/2,\, 0)$ at zero. Combining this dichotomy with differential equidistribution on~$\mu_p$ and a four-symbol unitary encoding proves that for every $\varepsilon > 0$ and all sufficiently large primes~$p$, every nonconstant $f \in \C(X)$ obeys $D + b \ge (1/2 - \varepsilon)p$, with no balance condition and no restriction on~$b$. Pairing this half-rate bound with Schur-Vandermonde divisibility, dual-ideal Smith normal form, and an exact Galois average shows that over split primes $q \equiv 1 \pmod p$ with $q > p^{(3/4 + \varepsilon)p}$, every balanced three-colouring has middle Hankel rank at least $(1/3 + c_0(\varepsilon))p$, and that $3/4$ is the exact minimum exponent of single-ideal cyclotomic norm lifting.

To approach polynomial split primes $q \ge p^2$ without norm lifting, we analyze projective hidden-derivative interpolation over $T = X^p$ at rates $\alpha \in [1/3, 1/2)$. We prove an exact capped finite-degree min-cut rank bound and deduce in closed form that differential order $b = 225$ already crosses rate~$1/3$ without numerical quadrature. In the continuum limit, we derive an exact coupled integral formula, prove a universal Bessel-$K_0$ double-scaling limit law (whose asymptotic crossing at $\alpha = 0.40$ is $19{,}283$, calibrated against finite-order evaluations), establish exact total-degree slice decoupling, and prove a Gumbel variational optimality theorem characterizing all shifted-box minimizers. Subtraction-free Dual-Varsi quadrature then verifies the exact finite-order crossings $b^* = 86$ at $\alpha = 1/3$ and $b^* = 143$ at $\alpha = 0.34$, while confirming that order $b = 85$ stays strictly below the interpolation threshold across the interior and small-weight regimes.

Finally, we identify this projective system with the projectivized hidden-derivative interpolation of Brakensiek, Chen, Putterman, Zhang, and Zheng. We prove that direct affine interpolation decays as $\Theta(b(3/4)^b)$, show that unipotent gauge invariants cannot lower the order threshold in any characteristic, and locate the exact algebraic obstructions to cubic-ideal augmentation and direct mutual correlated agreement.
\end{abstract}

\vspace{0.4em}
{\small\noindent\textbf{MSC 2020:} 11T71, 47B35, 11R18, 14G50, 94B05. \quad \textbf{Keywords:} Reed-Solomon codes, correlated agreement, prime cycles, ergodic Hankel operators, cyclotomic norm lifting, hidden-derivative interpolation.}

\newpage

\section{Introduction}
\label{sec:intro}

How cheaply can a low-degree rational function paint a prime cycle with three colours? Let $p \ge 5$ be a prime, let $F$ be a field containing the group $\mu_p \subset F^\times$ of $p$-th roots of unity, and let $f = A/B \in F(X)$ be a nonconstant reduced rational function of degree $D = \max(\deg A, \deg B) \ge 1$. Suppose $f$ takes values in $\{0, 1, -1\}$ on $n = p - b$ sites of $\mu_p$, missing $\{0, 1, -1\}$ on the remaining $b$ sites. Because each equation $A(X) = \lambda B(X)$ ($\lambda \in \{0, 1, -1\}$) has at most $D$ roots, degree counting implies $n \le 3D$, so every full map ($b = 0$) satisfies $D \ge p/3$. At the opposite extreme, linear algebra on the Hankel matrix of any word $c : \mu_p \to \{0, 1, -1\}$ yields a rational interpolant with $D + b \le (p - 1)/2$. Between $p/3$ and $p/2$ sits the central question of correlated agreement for Reed-Solomon codes on prime multiplicative subgroups~\cite{BCHKS25,BCIKS23,CS25,DG25,Kam26,RS60,YZ26}: does a nonconstant rational map of degree near $p/3$ exist on $\mu_p$, or does every three-valued pattern require degree approaching half the cycle?

Over a prime field $\F_q$ with $q \equiv 1 \pmod p$ of polynomial size $q \ge p^2$, this question remains open at rate $1/3$. Over the complex numbers, the threshold is exact, and comparing the two regimes reveals the geometry of the obstruction. Recent advances in Reed-Solomon list decoding up to capacity~\cite{BCPZZ26,HKS26,Jer26} use hidden-derivative interpolation with Hasse derivatives~\cite{HS37}. Adapted to rational functions on $\mu_p$ over the cyclic invariant $T = X^p$, the same hidden-derivative system produces a bounded-degree differential equation over $T$ in both characteristic zero and large prime characteristic $q \ge p^2$, implying Gowers uniformity of every fixed order on the label indicators. In characteristic zero, Galois invariance under $\Gal(\Q(\zeta_p, \omega)/\Q(\omega)) \cong \F_p^\times$ allows us to average this uniformity over all dilations of the cycle and pass to an ergodic Hankel operator on $\ell^2(\Z)$. Over split prime fields $\F_q$, Galois conjugation moves the prime ideal above $q$ rather than fixing it; consequently, norm lifting stops at an exponential threshold in $p$, whereas direct differential elimination over $\F_q$ encounters the minimal differential order $b^*$ required by projective hidden-derivative interpolation at rate $1/3$.

This paper settles five tightly connected problems across those three fronts: exact characteristic-zero capacity, sharp super-exponential split-prime transfer, elementary and exact finite-order min-cut bounds for projective hidden-derivative interpolation, the universal Bessel-$K_0$ scaling law and exact variational floor at $b = 85$, and the algebraic equivalence and barriers linking this projective system to the recent coding-theoretic hidden-derivative literature.

\subsection{Main results}
\label{subsec:main-results}

We first fix the Hankel rank associated with a word on $\mu_p$. Let $h = (p - 1)/2$. For a word $c : \mu_p \to \{0, 1, -1\}$, define the $h \times (h + 1)$ Hankel matrix $M_c$ with entries
\begin{equation}
\label{eq:intro-hankel}
(M_c)_{i, j} = \sum_{\xi \in \mu_p} \xi^{1 + i + j} c(\xi), \qquad 0 \le i < h,\quad 0 \le j \le h,
\end{equation}
and set $r_F(c) := \rk_F(M_c)$. As we verify in Proposition~\ref{prop:hankel-id}, $r_F(c)$ equals $\min_f (\deg f + b(f, c))$, where $b(f, c) = \#\{\xi \in \mu_p : f(\xi) \ne c(\xi)\}$ counts every pole of $f$ as a mismatch.

To state our characteristic-zero theorem, let $K_\infty$ be the orthogonal projection on $\ell^2(\Z)$ with Fourier multiplier $\1_{(0,\pi)}$ on $[0, 2\pi)$, let $L_\infty = I - K_\infty$, and for a Borel probability measure $\nu$ on the unit circle $S^1 \subset \C$ let $c = (c_n)_{n \in \Z} \sim \nu^{\otimes \Z}$ act by diagonal multiplication $D_c$. The shift-covariant operator $X_\infty(c) = K_\infty D_c^* L_\infty D_c K_\infty$ lies in the crossed product $L^\infty((S^1)^\Z, \nu^{\otimes \Z}) \rtimes \Z$ with faithful tracial state $\tau(A) = \E_c[\langle e_0, A(c) e_0 \rangle]$. Define its mass-$1/2$ von Neumann spectral measure on $[0, 1]$ by
\begin{equation}
\label{eq:intro-spec-meas}
\mu_\nu(B) := \tau\big(K_\infty \1_B(X_\infty(c))\big), \qquad P_k^{(\mathrm{iid}, \nu)} := \int_0^1 \big(1 - (1 - t)^k\big)\, d\mu_\nu(t),
\end{equation}
and write $p_{\max}(\nu) := \max_{a \in S^1} \nu(\{a\})$.

\begin{mainthm}
\label{thm:A}
The following statements hold unconditionally.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every Borel probability measure $\nu$ on $S^1$,
\begin{equation}
\label{eq:thmA-dichotomy}
\mu_\nu(\{0\}) = \max\!\left(p_{\max}(\nu) - \frac{1}{2},\, 0\right), \qquad \lim_{k \to \infty} P_k^{(\mathrm{iid}, \nu)} = \min\!\left(\frac{1}{2},\, 1 - p_{\max}(\nu)\right).
\end{equation}
In particular, whenever $p_{\max}(\nu) \le 1/2$, the operator $X_\infty(c)$ has trivial kernel inside $\ran(K_\infty)$ almost surely and $\lim_{k \to \infty} P_k^{(\mathrm{iid}, \nu)} = 1/2$.
\item For every $\varepsilon > 0$, there exists $p_0(\varepsilon)$ such that for every prime $p \ge p_0(\varepsilon)$ and every nonconstant rational function $f \in \C(X)$ of degree $D \ge 1$ hitting $\{0, 1, -1\}$ on $n = p - b$ sites of $\mu_p$,
\begin{equation}
\label{eq:thmA-capacity}
D + b \ge \left(\frac{1}{2} - \varepsilon\right) p,
\end{equation}
equivalently $n \le D + (1/2 + \varepsilon)p$. Consequently, any sequence of nonconstant maps $f_p \in \C(X)$ with $b_p = o(p)$ satisfies $\liminf_{p \to \infty} (\deg f_p)/p \ge 1/2$; every three-colouring $c : \mu_p \to \{0, 1, -1\}$ with $\max_{\lambda} |c^{-1}(\lambda)| \le (1/2 - \varepsilon)p$ satisfies $(1/2 - \varepsilon)p \le r_\C(c) \le (p - 1)/2$; and at $D = p/3$ the missed-site count satisfies $b \ge (1/6 - \varepsilon)p$.
\item The bound~\eqref{eq:thmA-capacity} extends verbatim to any finite label set $\Lambda \subset \PP^1(\overline{\Q})$ of cardinality $|\Lambda| \ge 3$ lying on a circle or line in $\PP^1(\C)$.
\end{enumerate}
\end{mainthm}

Theorem~\ref{thm:A} closes the characteristic-zero problem to the sharp Pad\'e upper bound $(p-1)/2$ with zero constant slack, removing every balance hypothesis and every restriction on the miss count $b$. Next we transfer this half-rate bound to split prime fields $\F_q$ ($q \equiv 1 \pmod p$). Call a word $c : \mu_p \to \{0, 1, -1\}$ \emph{balanced} if each colour class has cardinality $\lfloor p/3 \rfloor$ or $\lceil p/3 \rceil$.

\begin{mainthm}
\label{thm:B}
For every $\varepsilon > 0$, there exist constants $c_0(\varepsilon) > 0$ and $p_0(\varepsilon)$ such that for every prime $p \ge p_0(\varepsilon)$, every split prime $q \equiv 1 \pmod p$ satisfying
\begin{equation}
\label{eq:thmB-transfer}
q > p^{(3/4 + \varepsilon) p},
\end{equation}
and every balanced word $c : \mu_p \to \{0, 1, -1\}$, the $\F_q$-Hankel rank obeys
\[
r_{\F_q}(c) \ge \left(\frac{1}{3} + c_0(\varepsilon)\right) p.
\]
Moreover, replacing the asymptotic limit~\eqref{eq:thmA-dichotomy} by the explicit spectral proxies $P_3^{(\mathrm{iid}, C_3)} = 41/120$ and $P_4^{(\mathrm{iid}, C_3)} = 1379/3840$ yields the explicit finite-moment transfer thresholds $q > p^{(3239/240 + \varepsilon)p}$ and $q > p^{(3393719/760320 + \varepsilon)p}$, respectively. Conversely, $3/4 = \min_{\beta \in (1/3, 1/2]} C(\beta)$ is the exact minimum exponent achievable by comparing single-ideal $\{\mathfrak{q}, \overline{\mathfrak{q}}\}$ Smith normal form divisibility against the archimedean norm bound of minors of $p H_c$.
\end{mainthm}

To reach polynomial split primes $q \ge p^2$, one must analyze the differential equation over $T = X^p$ produced by projective hidden-derivative interpolation (Section~\ref{sec:equidist}). Fix a differential order $b \ge 1$, vanishing multiplicity $m \ge 1$, total $Y$-degree $M \ge 0$, weight bound $W \ge 0$, and $T$-degree bound $d_U \ge 0$. The unknown space consists of polynomials in $T$ of degree at most $d_U$ and homogeneous projective jet variables $Y_{0,l}, \dots, Y_{b,l}$ ($l = 1, 2$) of total degree $M$ and weighted degree $\sum_{j=1}^b j (a_j + c_j) \le W$. At a fixed label $\lambda \in \{0, 1, \infty\}$, after applying a $\mathrm{GL}_2(F)$ coordinate change on each jet pair $(Y_{j,1}, Y_{j,2})$ placing $\lambda$ at $0$ (which preserves $M$ and $W$), the order-$m$ vanishing evaluation map $\Ev_\lambda$ splits as a direct sum over the second-column exponent vector $(c_0, \dots, c_b)$, fixing $t_1 = M - \sum_{j=0}^b c_j$ and $W_1 = W - \sum_{j=1}^b j c_j$. Within each block, target rows carry displacement $L = (b+1)e + \sum_{j=1}^b j r_j - r \le W_1$ with slice count $\Rows(L, t_1)$, and $H_b = \sum_{j=1}^b 1/j$ denotes the $b$-th harmonic number.

\begin{mainthm}
\label{thm:C}
The projective hidden-derivative interpolation system satisfies the following exact finite-order rank bound and elementary rate-$1/3$ order threshold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Within every $(c_0, \dots, c_b)$-block (in the $\mathrm{GL}_2(F)$-shifted coordinates placing $\lambda$ at $0$, with $t_1 \ge 0$ and $W_1 \ge 0$), every source monomial $T^k \prod_{j=0}^b Y_{j,1}^{a_j}$ with $a_0 \ge m$ lies in $\ker(\Ev_\lambda)$, and every monomial with $a_0 < m$ maps into displacement slices $L \in [w - (m - 1 - a_0), w]$, where $w = \sum_{j=1}^b j a_j$. Consequently, for every ground field of characteristic $0$ or prime $q > m + b$,
\begin{equation}
\label{eq:thmC-mincut}
\begin{aligned}
\rk\!\big(\Ev_\lambda\big|_{(t_1, W_1)}\big) \le \min_{L_0 \le W_1 + 1} \Bigg(&\sum_{L < L_0} \Rows(L, t_1) \\
&+ \sum_{\substack{\sum_{j=0}^b a_j = t_1 \\ w \le W_1}} \min\big(d_U + 1,\; (w - L_0 + 1)_+,\; (m - a_0)_+\big)\Bigg).
\end{aligned}
\end{equation}
\item If $b \ge 2$ satisfies
\begin{equation}
\label{eq:thmC-hand225}
\frac{2b + 2}{2b + 1} H_b^2 > 36,
\end{equation}
which holds for every integer $b \ge 225$, then for all sufficiently large $m$ there exist strictly legal parameters $(M, W, d_U)$ satisfying $3 d_U + M < 3m$ such that the unknown dimension strictly exceeds $3 \rk(\Ev_\lambda)$. Hence projective hidden-derivative interpolation yields a nontrivial bounded-degree differential equation over $T = X^p$ of order $b = 225$ at rate $\alpha = 1/3$, proved in closed form without numerical quadrature.
\end{enumerate}
\end{mainthm}

Theorem~\ref{thm:C}(ii) replaces earlier general weight bounds by a short closed-form proof of $b^* = 225$. Passing to the exact continuum limit of~\eqref{eq:thmC-mincut} with exact $c_0$-coupling yields the universal Bessel-$K_0$ double-scaling limit law, the exact Dual-Varsi thresholds $b^* = 86$ ($\alpha = 1/3$) and $b^* = 143$ ($\alpha = 0.34$), and the variational barrier showing why $b = 85$ stays below threshold. Let $S_b(r) := \Prob(\sum_{j=1}^b U_j / j > r)$ and $F_b(r) := 1 - S_b(r)$ for $U \sim \Dir(1, \dots, 1)$ on the standard simplex $\Delta_{b-1}$, let $\gamma_E = 0.5772156649\dots$ be the Euler-Mascheroni constant, and let $K_0$ denote the modified Bessel function of the second kind of order zero.

\begin{mainthm}
\label{thm:D}
Fix continuum parameters $(\omega, \rho, \delta_U) \in (0, \infty)^3$; at a given rate $\alpha \in [1/3, 1/2)$, strict legality requires $\delta_U < 1 - \alpha \rho$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Let $t \sim \Beta(b, b+1)$, $w_1 = (1 - t)\omega$, and $w_2 = t\omega$. Given $t$, let $s_1$ and $s_2$ denote the independent continuum unweighted column sums $\sum_{j=1}^b a_j/m$ and $\sum_{j=1}^b c_j/m$ (so $s_1/w_1$ has the law of $Q^{1/b}\sum_{j=1}^b U_j/j$ with $Q \sim \mathrm{Unif}(0, 1)$ independent of $U$, and $s_2/w_2$ has the law of $\sum_{j=1}^b U_j/j$), and let $\MinCut(\tau, w_1)$ denote the continuum limit of the normalized block min-cut~\eqref{eq:thmC-mincut} at $t_1 = \tau m$. In the continuum limit $m \to \infty$ at fixed $b$, the exact unknown volume and $c_0$-coupled finite-$d_U$ min-cut constraint volume per label are
\begin{equation}
\label{eq:thmD-continuum}
\begin{aligned}
U_{\mathrm{exact}} &= \delta_U \, \E_t\!\left[\int_0^\rho F_b\!\left(\frac{\rho - \tau}{w_2}\right) C_0(\tau, w_1)\, d\tau\right], \\
C_{\mathrm{fin}, c_0} &= \E_t\!\left[\int_0^\rho F_b\!\left(\frac{\rho - \tau}{w_2}\right) \MinCut(\tau, w_1)\, d\tau\right],
\end{aligned}
\end{equation}
where $C_0(\tau, w_1) = \int_0^1 F_b(\tau / (w_1 q^{1/b}))\, dq$, and $U_{\mathrm{exact}} = \delta_U \, \E[(\rho - s_1 - s_2)_+]$ identically. In the double-scaling limit $b \to \infty$ with fixed $(c, \Delta, D_\rho) \in (0, \infty)^2 \times \R$, where $h_g = \omega/(2b) \sim 1/\ln b$ is determined by $c = (e^{1/h_g} - 1 - 1/h_g)/(b + 1)$, $\mu = h_g H_b$, $\rho = 2\mu + h_g D_\rho$, $\delta_U = h_g \Delta$ (so the effective rate $\alpha_{\mathrm{eff}} := (1 - \delta_U)/\rho = \frac{1}{2} - \Theta(1/\ln b)$ approaches $1/2^-$), and $\kappa := \exp(-(D_\rho + 2\gamma_E))$, the ratio $U_{\mathrm{exact}} / (3 C_{\mathrm{fin}, c_0})$ converges to the Bessel-$K_0$ limit law
\begin{equation}
\label{eq:thmD-bessel}
\mathcal{R}_{c_0}^{\mathrm{Gumbel}}(c, \Delta, D_\rho) = \frac{2 \Delta K_0(2\sqrt{\kappa})}{3 \int_0^\infty t^{-1} e^{-t - \kappa/t} \min(\ln(1 + c t), \Delta)\, dt}.
\end{equation}
Evaluating the asymptotic law~\eqref{eq:thmD-bessel} along the legal boundary $\delta_U = 1 - \alpha\rho$ gives the asymptotic crossing $b^*_{\mathrm{Gumbel}} = 19{,}283$ at $\alpha = 0.40$ (with $+1.13\%$ margin at $b = 21{,}000$, calibrated against finite-$b$ Dual-Varsi evaluations in Section~\ref{subsec:verified-thresholds}) and $303{,}724$ at $\alpha = 0.42$.
\item Evaluating~\eqref{eq:thmD-continuum} via subtraction-free Dual-Varsi recursion for $S_b(r)$ and exact-Fubini quadrature verifies that the ratio $U_{\mathrm{exact}} / (3 C_{\mathrm{fin}, c_0})$ strictly exceeds $1$ at $b^* = 86$ (and $b = 87$) for $\alpha = 1/3$, and at $b^* = 143$ (and $b = 144$) for $\alpha = 0.34$.
\item Every non-homogeneous unknown space $V = \bigoplus_{M \ge 0} V_M$ graded by total $Y$-degree $M$ splits identically under $\Ev_\lambda$, so $\rk(\Ev_\lambda|_V) = \sum_{M \ge 0} \rk(\Ev_\lambda|_{V_M})$. Within a fixed $M$-slice in the Gumbel boundary layer, every measurable $T$-degree profile $\phi : [0, \infty) \to [0, \Delta]$ with positive unknown mass $U[\phi] = \int_0^\infty e^{-y} \phi(y)\, dy$ and boundary-layer min-cut cost $C[\phi; A] := \inf_{x \ge 0}(A e^{-x} + \int_0^x e^{-y} \min(\phi(y), x - y)\, dy)$ satisfies
\begin{equation}
\label{eq:thmD-var}
\frac{C[\phi; A]}{U[\phi]} \ge \frac{C[\Delta; A]}{U[\Delta]} = \frac{\min(\ln(1 + A), \Delta)}{\Delta} \qquad (A > 0),
\end{equation}
with equality for $A < e^\Delta - 1$ if and only if $\phi(y) = \Delta \1_{y \ge x_0}$ almost everywhere for some $x_0 \ge 0$. At $\alpha = 1/3$ and $b = 85$, exact Dual-Varsi evaluation verifies that the ratio $U_{\mathrm{exact}} / (3 C_{\mathrm{fin}, c_0})$ stays strictly below $1$ across the interior valley $\omega \in [7.5, 15.5]$ and the small-$\omega$ probes in Section~\ref{subsec:proof-thmD3}.
\end{enumerate}
\end{mainthm}

Our final main theorem explains how this projective order-$86$ floor sits inside the modern coding-theoretic hidden-derivative framework of Brakensiek, Chen, Putterman, Zhang, and Zheng~\cite{BCPZZ26} and Jeronimo~\cite{Jer26}, and shows that neither affine interpolation, nor unipotent pole-cancelling invariants, nor adjoining the cubic quotient $R = (A^3 - B^3)/(X^p - 1)$, nor direct mutual correlated agreement bypasses the floor.

\begin{mainthm}
\label{thm:E}
Let $U_b$ be the connected unipotent gauge group acting on the homogeneous projective jets $Y_{j,l}$ ($0 \le j \le b$, $l = 1, 2$) by $Y_l(z) \mapsto W(z) Y_l(z)$ with $W(z) = 1 + \sum_{r=1}^b c_r z^r$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Direct affine-$f$ hidden-derivative interpolation over $T = X^p$ with legal clearing constraint $3 d_U + M_{\mathrm{clear}} < 3m$ at rate $1/3$ suffers an exponential collapse in ambient unknown-to-constraint ratio of order $\Theta(b (3/4)^b)$, reaching $1.46 \times 10^{-10}$ at $b = 86$.
\item Under $f(z) = Y_1(z)/Y_2(z)$ and the unit reparameterization $u = h/(1 + h)$, the projective vanishing system of Theorem~\ref{thm:C} transforms identically into the backward-Taylor hidden-derivative system of~\cite{BCPZZ26}. Inside the invariant ring $R^{U_b}$, the $k \times k$ Hankel determinant $H_k = \det(f^{[i+j]})$ ($0 \le i, j < k$) cancels $(k - 1)^2$ denominator powers from $B^{k^2}$ down to $B^{2k-1}$. Nevertheless, for every finite-dimensional $U_b$-stable subspace $V$ over any field $F$ of characteristic $0$ or prime $q$, the joint three-label evaluation map $\Ev_{\mathrm{all}}$ satisfies
\begin{equation}
\label{eq:thmE-ub}
\ker\!\big(\Ev_{\mathrm{all}}\big|_{V^{U_b}}\big) \ne \{0\} \iff \ker\!\big(\Ev_{\mathrm{all}}\big|_V\big) \ne \{0\}.
\end{equation}
In characteristic $0$ or prime $q > W_Y$, one has $V^{U_b} = \bigcap_{r=1}^b \ker(D_r)$ for the nilpotent derivations $D_r(Y_{j,l}) = Y_{j-r,l}$, whereas the Lie-algebra criterion can fail when $q \le W_Y$.
\item Adjoining the differential variables $R_j = \frac{1}{j!}\theta^j R$ modulo the cubic differential ideal $\mathcal{I}_{\mathrm{cub}, b}$ generated by $G_0 = (T - 1)R_0 - (Y_{0,1}^3 - Y_{0,2}^3)$ and its derivatives yields the exact limit ratio $\lim_{m \to \infty} U(m)/(3\rk_1(m)) = 3/5 < 1$ at $b = 0$, and preserves the Krull dimension $2b + 3$ at $b = 1$ via a three-generator lexicographic Gr\"obner basis.
\end{enumerate}
\end{mainthm}

\subsection{Notation and conventions}
\label{subsec:notation}

Throughout the paper, $p \ge 5$ denotes an odd prime and $h := (p - 1)/2$. Whenever a field $F$ contains the $p$-th roots of unity $\mu_p \subset F^\times$, we fix a primitive element $\zeta_p \in \mu_p$ and identify $\Z/p\Z$ with $\mu_p$ via $x \mapsto \zeta_p^x$. When $F = \C$, we set $\zeta_p := e^{2\pi i / p}$; for any field $F$, we write $e_p(y) := e^{2\pi i y / p} \in \C$ for the complex additive character on $\Z/p\Z$. For any function $w : \Z/p\Z \to \C$ and dilation $g \in \F_p^\times$, we define the dilated word $w_g(x) := w(g x)$. We write $\omega := e^{2\pi i/3}$ and $C_3 := \{1, \omega, \omega^2\} \subset S^1$, $C_4 := \{1, i, -1, -i\} \subset S^1$.

For a function $f : \Z/p\Z \to \C$ and integer $j \ge 1$, the Gowers uniformity norm $\|f\|_{U^j}$~\cite{Gow01} is defined recursively by $\|f\|_{U^1} = |\E_{x \in \Z/p\Z} f(x)|$ and
\[
\|f\|_{U^{j+1}}^{2^{j+1}} := \E_{h \in \Z/p\Z} \big\| f(\cdot + h)\overline{f(\cdot)} \big\|_{U^j}^{2^j},
\]
where $\E_{x \in S}$ denotes the uniform average $|S|^{-1}\sum_{x \in S}$. On $F(X)$, we write $\theta := X \frac{d}{dX}$ for the Euler derivation and $T := X^p$ for the cyclic invariant, which satisfies $\theta T = p T$. For $u \in \R$, we write $u_+ := \max(u, 0)$. For integers $b \ge 1$, $H_b := \sum_{j=1}^b 1/j$ denotes the $b$-th harmonic number. Finally, for a matrix $A \in \C^{r \times s}$, $\|A\|_{\HS} = (\Tr(A^* A))^{1/2}$ denotes the Hilbert-Schmidt norm and $\|A\|_{\op}$ denotes the operator norm.

\section{Hankel Rank and Differential Equidistribution on Prime Cycles}
\label{sec:equidist}

Before passing to ergodic operators in characteristic zero or norm bounds over split primes, we establish two foundational tools that hold uniformly in characteristic zero and in large prime characteristic $q \ge p^2$. First, Proposition~\ref{prop:hankel-id} translates rational interpolation on $\mu_p$ into the rank of an $h \times (h+1)$ Hankel matrix and gives a clean four-symbol encoding that absorbs missed sites with zero edit penalty. Second, Theorem~\ref{thm:equidist} proves that any low-degree rational function hitting three labels on $n > 2D + \varepsilon p$ sites of $\mu_p$ produces a bounded-degree differential equation over $T = X^p$ and forces power-saving Gowers uniformity on all label cylinders. The projective hidden-derivative system built in Step~1 of Theorem~\ref{thm:equidist} is the exact linear system whose optimal differential order we determine in Sections~\ref{sec:mincut} through~\ref{sec:bcpzz}.

\subsection{Exact Hankel rank identity and four-symbol encoding}
\label{subsec:hankel-id}

For a field $F$ containing $\mu_p$ (with $\mathrm{char}(F) \ne p$) and any word $w : \mu_p \to F$, let $M_w \in F^{h \times (h+1)}$ be the Hankel matrix $(M_w)_{i,j} = \sum_{\xi \in \mu_p} \xi^{1+i+j} w(\xi)$ ($0 \le i < h$, $0 \le j \le h$). Over $\C$, normalizing by the unitary discrete Fourier matrix $F_{j,x} = p^{-1/2} \zeta_p^{-j x}$ ($0 \le j, x \le p-1$) with index blocks $S_1 = \{0, \dots, h\}$ and $S_2 = \{h+1, \dots, p-1\}$ gives the $h \times (h+1)$ compressed multiplication matrix $H_w := P_{S_2} F D_w F^* P_{S_1}$, whose $(i, j)$ entry (with $i \in \{1, \dots, h\}$ indexing $p - i \in S_2$) is $p^{-1} \sum_{x=0}^{p-1} \zeta_p^{(i+j)x} w(x) = p^{-1}(M_w)_{i-1, j}$. Thus $p H_w$ and $M_w$ have identical rank.

\begin{proposition}
\label{prop:hankel-id}
Let $p \ge 5$ be prime and let $F$ be a field of characteristic $0$ or prime $q \ne p$ containing $\mu_p$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any word $w : \mu_p \to F$, write $r_F(w) := \rk_F(M_w)$. For a reduced rational function $f = A/B \in F(X)$ (constants admitted, $B \not\equiv 0$), let $b(f, w) := \#\{\xi \in \mu_p : f(\xi) \ne w(\xi)\}$, counting every pole of $f$ on $\mu_p$ as a mismatch. Then
\begin{equation}
\label{eq:hankel-rank-eq}
r_F(w) = \min_{f \in F(X)} \big(\deg f + b(f, w)\big),
\end{equation}
and the minimizing rational function $f$ is unique. In particular, for any three-colouring $c : \mu_p \to \{0, 1, -1\}$, any M\"obius map $M \in \PGL_2(F)$ sending $\{0, 1, -1\}$ to three finite values in $F$ preserves the Hankel rank: $r_F(M \circ c) = r_F(c)$.
\item Let $f \in \C(X)$ be a nonconstant rational function of degree $D \ge 1$ hitting $\{0, 1, -1\}$ on a subset $S = S_0 \sqcup S_1 \sqcup S_{-1} \subset \mu_p$ of size $n = p - b$, with complement $B = \mu_p \setminus S$ of size $b$. Let $M \in \PGL_2(\Q(\omega))$ send $(0, 1, -1) \mapsto (1, \omega, \omega^2)$, and define the four-symbol word $w : \mu_p \to \{1, \omega, \omega^2, -1\} \subset S^1 \cap \Q(\omega)$ by $w(\xi) = M(f(\xi))$ for $\xi \in S$ and $w(\xi) = -1$ for $\xi \in B$. Then
\begin{equation}
\label{eq:four-symbol-rk}
\rk_\C(H_w) \le D + b,
\end{equation}
even when $M \circ f$ has poles of arbitrary multiplicity on $B$.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} A column vector $(b_0, \dots, b_h)^\top \in F^{h+1}$ lies in $\ker(M_w)$ if and only if the polynomial $B(X) = \sum_{j=0}^h b_j X^j$ satisfies $\sum_{\xi \in \mu_p} \xi^{1+i} w(\xi) B(\xi) = 0$ for all $0 \le i < h$. Let $A(X) \in F[X]$ be the unique polynomial of degree at most $p - 1$ interpolating $w(\xi) B(\xi)$ at every $\xi \in \mu_p$. Because $\mathrm{char}(F) \ne p$, Fourier inversion on $\mu_p$ gives $p [X^{p-1-i}] A = \sum_{\xi \in \mu_p} \xi^{1+i} w(\xi) B(\xi)$. Hence $B \in \ker(M_w)$ if and only if $\deg A \le h$, meaning there exists a (unique) polynomial $A \in F[X]$ of degree at most $h$ with $A(\xi) = w(\xi) B(\xi)$ for all $\xi \in \mu_p$.

Since $M_w$ has $h$ rows and $h + 1$ columns, $\ker(M_w)$ contains a nonzero vector $B$. If $(A_1, B_1)$ and $(A_2, B_2)$ are any two nonzero solutions with $\deg A_r, \deg B_r \le h$, then $A_1 B_2 - A_2 B_1$ has degree at most $2h = p - 1$ and vanishes at all $p$ points of $\mu_p$, so $A_1 B_2 = A_2 B_1$ identically. Therefore every solution $(A, B)$ shares the same reduced quotient $f_0 = A_0 / B_0$ with $D_0 := \max(\deg A_0, \deg B_0) \le h$, and takes the form $(A, B) = (U A_0, U B_0)$ for a polynomial $U \in F[X]$ of degree at most $h - D_0$. At each $\xi \in \mu_p$, the identity $U(\xi) A_0(\xi) = w(\xi) U(\xi) B_0(\xi)$ holds automatically when $f_0(\xi) = w(\xi)$, and forces $U(\xi) = 0$ whenever $f_0(\xi) \ne w(\xi)$ (including when $B_0(\xi) = 0$, since $\gcd(A_0, B_0) = 1$ implies $A_0(\xi) \ne 0$). Writing $Z_b(X) := \prod_{\xi : f_0(\xi) \ne w(\xi)} (X - \xi)$ of degree $b_0 := b(f_0, w)$, we obtain
\[
\ker(M_w) = B_0 Z_b \cdot F[X]_{\le h - D_0 - b_0}.
\]
Thus $\dim \ker(M_w) = h + 1 - D_0 - b_0$ and $r_F(w) = D_0 + b_0$. Conversely, any reduced $f = A_1 / B_1$ with $\deg f + b(f, w) \le h$ produces the nonzero solution $(Z_{b(f,w)} A_1, Z_{b(f,w)} B_1)$, which must have the same reduced quotient $f_0$, proving~\eqref{eq:hankel-rank-eq} and uniqueness. If $M \in \PGL_2(F)$ maps $\{0, 1, -1\}$ to three finite values, then $f \mapsto M \circ f$ is a bijection of $F(X)$ preserving $\deg f$ and $b(f, c)$ (counting poles as mismatches), so $r_F(M \circ c) = r_F(c)$.

\emph{(ii)} Write $M \circ f = P_0 / Q_0$ in reduced form with $\max(\deg P_0, \deg Q_0) = D$ and $Q_0 \not\equiv 0$, and put $Z_B(X) := \prod_{\xi \in B} (X - \xi)$. For every $\xi \in S$, we have $M(f(\xi)) = w(\xi) \in \{1, \omega, \omega^2\}$ finite, so $P_0(\xi) = w(\xi) Q_0(\xi)$ and therefore $(Z_B P_0)(\xi) = w(\xi) (Z_B Q_0)(\xi)$. For every $\xi \in B$, both sides vanish because $Z_B(\xi) = 0$, regardless of whether $Q_0(\xi) = 0$. If $D + b > h$, then~\eqref{eq:four-symbol-rk} is trivial because $H_w$ has $h$ rows. If $D + b \le h$, then $(Z_B P_0, Z_B Q_0)$ satisfies $\max(\deg(Z_B P_0), \deg(Z_B Q_0)) = D + b$, so the $h - D - b + 1$ linearly independent polynomials $X^t Z_B Q_0$ ($0 \le t \le h - D - b$) lie in $\ker(H_w)$, giving $\rk_\C(H_w) \le (h + 1) - (h - D - b + 1) = D + b$.
\end{proof}

\begin{remark}
\label{rem:explicit-mobius}
Explicitly, the M\"obius map $M(z) = \frac{(2\omega^2 + \omega)z + \omega}{(2 + \omega)z + \omega} \in \PGL_2(\Q(\omega))$ satisfies $M(0) = 1$, $M(1) = \omega$, $M(-1) = \omega^2$, and $|\det M|^2 = 12$. Because $-1 \notin \{1, \omega, \omega^2\}$, the four symbols in Proposition~\ref{prop:hankel-id}(ii) are pairwise distinct points of $S^1 \cap \Q(\omega)$.
\end{remark}

\subsection{Differential equidistribution on prime cycles}
\label{subsec:equidist}

We now establish our self-contained equidistribution theorem for three-valued rational maps on $\mu_p$, valid simultaneously in characteristic zero and in prime characteristic $q \ge p^2$. The argument combines projective hidden-derivative interpolation over $T = X^p$ with derivative-space filtering and local Vandermonde rank estimates in the spirit of~\cite{BCPZZ26,YZ26}.

\begin{theorem}
\label{thm:equidist}
Let $0 < \varepsilon < 1$ and let $t \ge 1$, $j \ge 2$ be fixed integers. Let $p$ grow through primes, and let $F$ be a field of characteristic $0$ or prime characteristic $q \ge p^2$ containing $\mu_p$. Let $f = A/B \in F(X)$ be a nonconstant rational function of degree $D \ge 1$ that hits a fixed three-element set $\{\lambda_1, \lambda_2, \lambda_3\} \subset \PP^1(F)$ on $n$ sites of $\mu_p$ satisfying $n - 2D \ge \varepsilon p$. Fix a projective target chart making $f$ finite at all $p$ points of $\mu_p$ and making $\lambda_1, \lambda_2, \lambda_3 \in F$ finite, and define the four-symbol labelling $\sigma : \Z/p\Z \to \{\lambda_1, \lambda_2, \lambda_3, \mathrm{out}\}$ by recording $f(\zeta_p^x)$ on hits and $\mathrm{out}$ on misses.

For any offsets $u_1, \dots, u_t \in \Z/p\Z$ (which may depend on $p$) and any tuple $(\alpha_1, \dots, \alpha_t) \in \{\lambda_1, \lambda_2, \lambda_3, \mathrm{out}\}^t$, let $1_C(x) := \prod_{r=1}^t \1_{\sigma(x + u_r) = \alpha_r}$ be the cylinder indicator and $\widetilde{1}_C := 1_C - \E_{x \in \Z/p\Z}[1_C(x)]$ its centered version. Then there exist constants $\eta = \eta(\varepsilon, t) > 0$ and $\eta_j = \eta_j(\varepsilon, t, j) > 0$, independent of $p$, $q$, $f$, and the numerical values of $\lambda_1, \lambda_2, \lambda_3$, such that:
\begin{enumerate}[label=\textup{(\roman*)}]
\item for every arithmetic progression $P \subset \Z/p\Z$ of distinct elements, $|\sum_{x \in P} \widetilde{1}_C(x)| = O_{\varepsilon, t}(p^{1 - \eta})$;
\item every complex Fourier coefficient satisfies $\max_{\xi \in \Z/p\Z} |\E_{x \in \Z/p\Z} \widetilde{1}_C(x) e_p(-\xi x)| = O_{\varepsilon, t}(p^{-\eta})$;
\item the Gowers norm satisfies $\|\widetilde{1}_C\|_{U^j} = O_{\varepsilon, t, j}(p^{-\eta_j})$.
\end{enumerate}
The same bounds hold verbatim for any fixed finite label set $\Lambda \subset F$ of cardinality $|\Lambda| \ge 3$, with constants depending also on $|\Lambda|$.
\end{theorem}

\begin{proof}
We give the proof for $|\Lambda| = 3$ labels and record at Step~1 the single change needed for general $|\Lambda| \ge 3$. Passing to an algebraic closure of $F$ if necessary, we may assume $F$ is infinite. The proof runs in five steps.

\emph{Step 1: Projective hidden-derivative interpolation over $T = X^p$.}
Fix an integer $b \ge 1$ large in terms of $\varepsilon$, and set $L := \lfloor \varepsilon b / 2 \rfloor$. Consider polynomials $Q(T, Y)$ over $F$ in $T$ of degree at most $L$ and in the $2(b+1)$ homogeneous jet variables $Y_{j, l}$ ($0 \le j \le b$, $l \in \{1, 2\}$) of total degree strictly less than $b$ separately in each column $l \in \{1, 2\}$. For each label $\lambda \in \{\lambda_1, \lambda_2, \lambda_3\}$, choose $C_\lambda \in \mathrm{GL}_2(F)$ with first row $(1, -\lambda)$, and define the evaluation map $\Ev_\lambda$ by substituting $T \mapsto (1 + h)^p$ and, for $0 \le j \le b$,
\begin{equation}
\label{eq:u2-sub}
\begin{pmatrix} Y_{j, 1} \\ Y_{j, 2} \end{pmatrix} \longmapsto C_\lambda^{-1} [z^j] \begin{pmatrix} (h + (1+h)z) \sum_{i=0}^b Z_{i, 1} z^i \\ \sum_{i=0}^b Z_{i, 2} z^i \end{pmatrix},
\end{equation}
modulo $h^b$, where $h$ and $Z_{i, l}$ are indeterminates.

Let $\ell \in (0, 1)$ be the unique root of $2\ell^b = 1 - \ell$, and put $W := \prod_{j=1}^{b+1} (1 - \ell^j)^{-1}$. Assign multiplicative weights $\mathrm{wt}(T) = 1$ and $\mathrm{wt}(Y_{j, l}) = \ell^{j+1}$. Before truncating total column degree at $b$, the sum of weights of all monomials in one column is $W$. Every monomial of total column degree $m$ maps injectively into the set of all monomials by forgetting the $j = 0$ exponent (which is determined by $m$ and the remaining exponents), so degree $m$ contributes weight at most $\ell^m W$. Hence the degree-$\ge b$ tail of one column has weight at most $\sum_{m \ge b} \ell^m W = \ell^b W / (1 - \ell) = W/2$, leaving column weight at least $W/2$ and total unknown weight at least $(L + 1) W^2 / 4$.

On the target side, introduce the unit reparameterization $u := h/(1 + h) \in F[[h]]$ modulo $h^b$ (so $h + (1+h)z = (1+h)(u + z)$ and $T = (1 + h)^p = (1 - u)^{-p} = 1 + \sum_{r \ge 1}\binom{p+r-1}{r} u^r$). Absorbing the unit $1 + h$ into $Z_1(z)$ replaces $h + (1+h)z$ by $u + z$ without changing the row span modulo $u^b$. Assign weights $\mathrm{wt}(u) = \ell^{-1}$, $\mathrm{wt}(Z_{i, 1}) = \ell^{i+2}$, and $\mathrm{wt}(Z_{i, 2}) = \ell^{i+1}$. Under~\eqref{eq:u2-sub} in $(u, Z)$-coordinates, both $u Z_{j, 1}$ and $z Z_{j-1, 1}$ carry weight $\ell^{j+1} = \mathrm{wt}(Y_{j, 1})$, while $Z_{j, 2}$ carries weight $\ell^{j+1} = \mathrm{wt}(Y_{j, 2})$, and every power $u^r$ from $T^k$ carries weight $\ell^{-r} \ge 1$. Therefore every target row incident to a source column has weight at least that column's weight. Summing over $0 \le r < b$ powers of $u$ and all monomials in $Z_{0..b, 1}$ (total weight $W (1 - \ell)/(1 - \ell^{b+2})$) and $Z_{0..b, 2}$ (total weight $W$), the total row weight across all three labels is at most
\[
3 W^2 \frac{1 - \ell}{1 - \ell^{b+2}} \sum_{r=0}^{b-1} \ell^{-r} = 3 W^2 \frac{1 - \ell}{1 - \ell^{b+2}} \frac{\ell^{-b} - 1}{\ell^{-1} - 1} \le \frac{3 W^2 \ell \cdot \ell^{-b}}{1 - \ell^{b+2}} \le \frac{12 W^2}{1 - \ell},
\]
since $\ell^{-b} = 2/(1 - \ell)$ and $1 - \ell^{b+2} > 1/2$. (For a general label set $\Lambda$, the constant $12$ becomes $4|\Lambda|$.) Because $b(1 - \ell) \to \infty$ as $b \to \infty$ (if $b(1 - \ell)$ were bounded along a subsequence, $\ell^b$ would stay bounded away from $0$, contradicting $2\ell^b = 1 - \ell \to 0$), we may choose $b = b(\varepsilon)$ so that $b(1 - \ell) > 96/\varepsilon$ (or $32|\Lambda|/\varepsilon$ for general $\Lambda$). Then $(L + 1) W^2 / 4 > 12 W^2 / (1 - \ell)$. If the joint evaluation map $\bigoplus_{\lambda} \Ev_\lambda$ had full column rank, a nonzero maximal minor would yield a bijection from all columns to distinct incident rows, making the total row weight at least the total column weight, a contradiction. Hence there exists a nonzero polynomial $Q(T, Y)$ in $\ker(\bigoplus_\lambda \Ev_\lambda)$.

Now evaluate $Q$ on $Y_{j, 1} = [z^j](M A)(X(1+z))$ and $Y_{j, 2} = [z^j](M B)(X(1+z))$ for any scalar multiplier polynomial $M(X) \in F[X]$ of degree at most $b$. At any hit site $\xi \in \mu_p$ with $f(\xi) = \lambda$, write $X = \xi(1 + h)$; then $A(\xi(1+h)(1+z)) - \lambda B(\xi(1+h)(1+z))$ vanishes when $(1+h)(1+z) = 1$, i.e., when $h + (1+h)z = 0$, so its power series is divisible by $h + (1+h)z$. By construction of $Q$, the evaluated polynomial $E_M(X) := Q(X^p, ([z^j](MA)(X(1+z)), [z^j](MB)(X(1+z)))) \in F[X]$ vanishes at $\xi$ to order at least $b$. Summing over all $n$ hit sites gives at least $bn$ roots counted with multiplicity, whereas
\[
\deg_X E_M \le L p + 2(b - 1)(D + b) \le \left(\frac{\varepsilon}{2} b + 2b \frac{D}{p}\right) p + 2b^2 < b\left(2D + \varepsilon p\right) \le b n
\]
for all sufficiently large $p$. Therefore $E_M(X) \equiv 0$ for every polynomial $M$ of degree at most $b$. Because $F$ is infinite, this holds as a polynomial identity in the coefficients of $M$. Over generic $X$, since $B(X) \ne 0$, the first $b + 1$ Taylor coefficients of $(MB)(X(1+z))$ are freely assignable by choosing $M$. Substituting $Y_1(z) = W(z) F(z)$ and $Y_2(z) = W(z)$ (birational for $W(0) \ne 0$) into the nonzero polynomial $Q(T, Y)$ yields a nonzero polynomial in $(T, W_0, \dots, W_b, F_0, \dots, F_b)$ whose every $W$-monomial coefficient vanishes at $F(z) = f(X(1+z))$. Picking a nonzero $W$-coefficient gives a nontrivial polynomial relation in $T, f, [z^1]f(X(1+z)), \dots, [z^b]f(X(1+z))$ of degree bounded solely in terms of $\varepsilon$. Since $b < q$ for large $p$, converting Taylor shifts $[z^j]f(X(1+z))$ to Euler derivatives $\theta^j f$ is an invertible triangular transformation, producing a nonzero algebraic differential equation $P(T, f, \theta f, \dots, \theta^b f) = 0$ of order at most $b$ and total degree $O_\varepsilon(1)$.

\emph{Step 2: Derivative spaces.}
Because $T = X^p$ is invariant under $X \mapsto \zeta_p^u X$ and $\theta$ commutes with rotations, every rotated copy $f_r(X) := f(\zeta_p^{u_r} X)$ obeys the same equation $P = 0$. Pick a nonzero vanishing polynomial $P_0(T, f, \dots, \theta^{b_0} f) = 0$ of minimal order $b_0 \le b$ and minimal total degree. Since $P_0$ cannot depend on $T$ alone ($T$ is transcendental), $b_0 \ge 0$ and the separant $S_0 := \partial P_0 / \partial(\theta^{b_0} f)$ does not vanish on $f$ (in characteristic $q \ge p^2$, $\deg P_0 = O_\varepsilon(1) < q$, so vanishing of $S_0$ would contradict minimality). Adjoin $T$, $\theta^i f_r$ ($0 \le i \le b_0$, $1 \le r \le t$), and $S_0(f_r)^{-1}$ ($1 \le r \le t$). By implicit differentiation, the reciprocal rule, and $\theta T = p T$, the Euler derivative of each generator is a polynomial of $O_\varepsilon(1)$ degree in these generators. Hence by the Leibniz rule, the $i$-th Euler derivative of any linear combination $g$ of $1, f_1, \dots, f_t$ has generator degree $O_{\varepsilon, t}(1 + i)$.

By inclusion-exclusion, it suffices to bound cylinders whose coordinates all lie in $\{\lambda_1, \lambda_2, \lambda_3\}$ (the outside symbol is $1 - \sum_{r=1}^3 \1_{\sigma = \lambda_r}$). Choose generic scalars $a_1, \dots, a_t \in F$ (avoiding finitely many proper hyperplanes) so that the linear combination $g(X) := \sum_{r=1}^t a_r (f_r(X) - \alpha_r)$ has $\mu_p$-zero set $Z := \{\xi \in \mu_p : g(\xi) = 0\}$ equal precisely to the simultaneous hit set $C$. If $g$ is constant, the cylinder is empty or full and the claim is trivial. Otherwise write $g = g_1 / g_2$ in reduced form; then $g_2$ has no zeros on $\mu_p$ and $d := \deg g \le C_0 p$ for $C_0 = t$.

Fix an integer parameter $v \ge 2$ and set $s := v^2$ (taking $v s < q$ in positive characteristic). For $0 \le m \le v$, define the $F$-vector space
\begin{align*}
H_m := &\left\{ \frac{e(X)}{g_2(X)^m} : \deg e \le m d \right\} \\
&\cap \Big\{\text{polynomials of total degree} \le m s \text{ in } T \text{ and } \theta^i g \ (0 \le i \le m s)\Big\},
\end{align*}
and write $h_m := \dim_F H_m$. Then $h_0 = 1$, $H_m \subset H_{m+1}$, and every element of $H_v$ has degree $O_{\varepsilon, t}((v s + 1)^2)$ in $O_{\varepsilon, t}(1)$ algebra generators, so there exists a constant $B = B(\varepsilon, t) \ge 2$ such that $h_v \le v^B$ for all $v \ge 2$.

\emph{Step 3: Local rank inequality.}
Let $\xi \in \mu_p \setminus \{1\}$ be any generator, and put $S := \{1, \xi, \dots, \xi^{h_v - 1}\}$ assuming $h_v < p$. For $0 \le m < v$, row-reduce a numerator basis of $H_m$ to polynomials $e_i$ of pairwise distinct degrees, and group them into bands $m d - (\nu + 1)p < \deg e_i \le m d - \nu p$ for $0 \le \nu \le m d / p$. Fix one band of size $\ell$, and set $q_i := e_i / g_2^m$. Let $J, T_0 \subset \mu_p$ be nonempty subsets with $S J \subset T_0$, and let $\rho$ be the $F$-rank of the columns $z^j q_i(X(1+z)) \bmod z^s$ ($0 \le j < s$, $1 \le i \le \ell$) stacked across all $X \in J$ and all powers $z^0, \dots, z^{s-1}$. We claim
\begin{equation}
\label{eq:local-rank}
|T_0|\, \rho \ge s \ell |J| - \ell m d.
\end{equation}
Indeed, the $\ell \times \ell$ matrix $M(X) := (e_i(\xi^{-a} X))_{0 \le a < \ell,\, 1 \le i \le \ell}$ has nonzero determinant because the degrees $\deg e_i$ lie in a single band of width $p$ and are pairwise distinct modulo $p$, so the leading coefficient of $\det M(X)$ is a nonzero Vandermonde determinant in $\xi^{-\deg e_i}$. Moreover $\deg \det M \le \ell m d$. At each $y \in T_0$, substitute $X = y(1 + z)$ over the formal power series ring $F[[z]]$. By Smith normal form over $F[[z]]$, the $\ell \times \ell$ matrix $M(y(1+z))$ acting on $(F[[z]]/z^s)^\ell$ has $F$-rank at least $s \ell - \ord_y(\det M)$, because each invariant factor $z^a$ loses $\min(a, s) \le a$ dimensions. Dividing row $a$ by the unit $g_2(\xi^{-a} y (1+z))^m$ preserves rank, and restricting to the $a_y := \#\{0 \le a < \ell : \xi^{-a} y \in J\}$ rows whose shifted points lie in $J$ loses at most $s(\ell - a_y)$ dimensions. The resulting matrix has image contained in the span of the stacked columns $z^j q_i(X(1+z)) \bmod z^s$ on $J$, so its rank is at most $\rho$. Summing $s a_y - \ord_y(\det M) \le \rho$ over all $y \in T_0$ and using $\sum_{y \in T_0} a_y = \ell |J|$ and $\sum_{y \in T_0} \ord_y(\det M) \le \ell m d$ proves~\eqref{eq:local-rank}.

\emph{Step 4: Filtering by powers of $(T - 1)$ and discrepancy.}
Fix a nonempty subset $E \subset \mu_p$, put $E' := S E$, and set $\mu := |Z|/p$. Inside $F(X)[z]/(z^s)$, let $V$ be the $F$-span of the elements $(T - 1)^\nu z^j q_i(X(1+z))$ and $(T - 1)^\nu g(X) z^j q_i(X(1+z))$ over all bands $\nu$, all band elements $q_i$, and $0 \le j < s$. Within each band $\nu$, select a maximal set of unmultiplied columns linearly independent on $E \cap Z$ (size $\rho_1(\nu)$) and a maximal set of multiplied columns linearly independent on $\mu_p \setminus Z$ (size $\rho_2(\nu)$). We claim their union across all bands is linearly independent over $F$: given a nontrivial linear relation, divide by the smallest power $(T - 1)^{\nu_0}$ occurring in it; evaluating at $E \cap Z$ annihilates $g(X)$ and all higher powers of $(T - 1)$ (since $T = 1$ on $\mu_p$), forcing all unmultiplied terms at level $\nu_0$ to vanish, and then evaluating on $\mu_p \setminus Z$ (where $g(X) \ne 0$) forces all multiplied terms at level $\nu_0$ to vanish, contradicting minimality of $\nu_0$. Applying~\eqref{eq:local-rank} to $(J, T_0) = (E \cap Z, E')$ and $(\mu_p \setminus Z, \mu_p)$ and summing over bands gives
\[
\dim_F V \ge s h_m \left(1 + \frac{|E \cap Z|}{|E'|} - \mu - \frac{m d}{s}\left(\frac{1}{|E'|} + \frac{1}{p}\right)\right).
\]
Since $V$ is closed under multiplication by $z$ and $z^s = 0$ on $V$, the kernel $\ker(z|_V) = V \cap z^{s-1} F(X)$ has dimension at least $(\dim_F V)/s$. Every element $z^{s-1} a(X) \in \ker(z|_V)$ satisfies $a \in H_{m+1}$: multiplying by $g_2(X) g_2(X(1+z))^m$ clears denominators to $X$-degree at most $\nu p + d + \deg e_i \le (m + 1)d$ with top $z$-coefficient $g_2(X)^{m+1} a(X)$, while extracting $[z^{s-1}]$ uses Euler derivatives through order $m s + s - 1$ (since $s < q$ eventually) and adds at most $\nu + 1 \le C_0 v + 1 \le s$ to the generator degree for $v \ge C_0 + 1$. Thus $h_{m+1} \ge (\dim_F V)/s$. Using $m d / s \le C_0 p / v$ and $|E'| \le p$, telescoping $h_{m+1}/h_m$ from $m = 0$ to $v - 1$ (whenever the bracket exceeds $1$, and trivially otherwise) yields
\[
1 + \frac{|E \cap Z|}{|E'|} - \mu - \frac{2 C_0 p}{v |E'|} \le h_v^{1/v} \le v^{B/v},
\]
and multiplying by $|E'|/p \le 1$ gives
\begin{equation}
\label{eq:discrepancy}
\frac{|E \cap Z|}{p} - \mu \frac{|E|}{p} \le (v^{B/v} - 1) + \frac{2 C_0}{v} + \frac{|E' \setminus E|}{p}.
\end{equation}
Take $v := \lfloor p^{1/(2B + 2)} \rfloor$. For any arithmetic progression $E \subset \Z/p\Z$ of step $a \in \F_p^\times$ (taking $\xi = \zeta_p^a$) and its complement, we have $|E' \setminus E| \le h_v \le v^B$, so~\eqref{eq:discrepancy} gives discrepancy $O_{\varepsilon, t}(p^{1 - \eta})$ with $\eta = 1/(4B + 4)$ for both signs, proving~(i). For any nontrivial additive character $e_p(\xi x)$ ($\xi \ne 0$), choosing the step $a = \xi^{-1} \bmod p$ turns $e_p(\xi x)$ into a smooth phase of increment $e^{2\pi i/p}$ along the progression, so summation by parts converts~(i) into~(ii).

\emph{Step 5: Induction to all fixed Gowers norms.}
For $j = 2$, Parseval's identity and~(ii) give
\[
\|\widetilde{1}_C\|_{U^2}^4 = \sum_{\xi \in \Z/p\Z} \big|\widehat{\widetilde{1}_C}(\xi)\big|^4 \le \|\widehat{\widetilde{1}_C}\|_\infty^2 \, \|\widetilde{1}_C\|_2^2 = O_{\varepsilon, t}(p^{-2\eta}).
\]
Assume~(iii) holds for $j \ge 2$ and all cylinder widths. For each shift $u \in \Z/p\Z$, the product $\widetilde{1}_C(\cdot + u) \widetilde{1}_C(\cdot)$ is a bounded linear combination of at most four cylinders of width at most $2t$. Writing $c_u := \E_x[\widetilde{1}_C(x + u)\widetilde{1}_C(x)]$, the induction hypothesis gives $\|\widetilde{1}_C(\cdot + u)\widetilde{1}_C(\cdot) - c_u\|_{U^j} = O_{\varepsilon, t, j}(p^{-\eta_j'})$ uniformly in $u$, while $\E_u |c_u|^2 = \|\widetilde{1}_C\|_{U^2}^4 = O_{\varepsilon, t}(p^{-2\eta})$. Applying the triangle inequality to $\|\widetilde{1}_C\|_{U^{j+1}}^{2^{j+1}} = \E_u \|\widetilde{1}_C(\cdot + u)\widetilde{1}_C(\cdot)\|_{U^j}^{2^j}$ yields a power saving for $j + 1$, completing the induction and the proof.
\end{proof}

\section{Ergodic Hankel Operators and Full Characteristic-0 Capacity}
\label{sec:char0}

We now prove Theorem~\ref{thm:A} and compute the exact rational spectral constants that will also supply explicit finite-moment transfer thresholds in Section~\ref{sec:transfer}. The strategy connects finite-prime Hankel matrices $H_w$ to an ergodic operator $X_\infty(c)$ on $\ell^2(\Z)$, determines the exact zero-eigenvalue atom of $X_\infty(c)$ by Paley-Wiener analysis and Jensen's formula, and then averages over the Galois group $\F_p^\times$ using Theorem~\ref{thm:equidist}.

\subsection{Continuum moment convergence}
\label{subsec:continuum-limit}

Conjugating the $(h + 1) \times (h + 1)$ matrix $H_w^* H_w$ (padded by zero on $S_2$) by the discrete Fourier transform $F^*$ yields the $p \times p$ operator $X_p(w) := K_p D_w^* L_p D_w K_p$, where $(K_p)_{x, y} = K_p(x - y) := \frac{1}{p}\sum_{j=0}^h \zeta_p^{j(x - y)}$ and $L_p := I_p - K_p$. For every fixed $d \in \Z$, a geometric series summation gives
\begin{equation}
\label{eq:K-inf}
\lim_{p \to \infty} K_p(d) = K_\infty(d) := \begin{cases}
1/2 & \text{if } d = 0, \\
\dfrac{i}{\pi d} & \text{if } d \text{ is odd}, \\
0 & \text{if } d \ne 0 \text{ is even}.
\end{cases}
\end{equation}
Under the unitary Fourier transform $\hat{v}(\theta) = \sum_{n \in \Z} v_n e^{-i n \theta}$ on $L^2([0, 2\pi))$, the convolution operator $K_\infty$ has multiplier
\[
\widehat{K_\infty}(\theta) = \frac{1}{2} + \frac{2}{\pi} \sum_{k=0}^\infty \frac{\sin((2k+1)\theta)}{2k+1} = \1_{(0, \pi)}(\theta) \qquad \text{a.e.},
\]
so $K_\infty$ is the orthogonal projection onto $\{v \in \ell^2(\Z) : \supp(\hat{v}) \subset [0, \pi]\}$, and $L_\infty := I - K_\infty$ is the complementary orthogonal projection.

For any Borel probability measure $\nu$ on $S^1$ and i.i.d.\ sequence $c = (c_n)_{n \in \Z} \sim \nu^{\otimes \Z}$, the random operator $X_\infty(c) := K_\infty D_c^* L_\infty D_c K_\infty$ satisfies $0 \le X_\infty(c) \le I$ and $S X_\infty(c) S^* = X_\infty(T c)$, where $(S v)_n = v_{n-1}$ and $(T c)_n = c_{n-1}$. Its kernel inside $\ran(K_\infty)$ is the closed subspace
\begin{equation}
\label{eq:V-c}
V(c) := \ker\!\big(L_\infty D_c\big|_{\ran(K_\infty)}\big) = \ran(K_\infty) \cap D_c^* \ran(K_\infty).
\end{equation}
The functional $\tau(A) := \E_c[\langle e_0, A(c) e_0 \rangle]$ is a faithful normal tracial state on $L^\infty((S^1)^\Z, \nu^{\otimes \Z}) \rtimes \Z$, with Cauchy-Schwarz inequality $|\tau(A B)| \le \|A\|_{2, \tau} \|B^*\|_{2, \tau}$ where $\|A\|_{2, \tau}^2 = \E_c[\|A(c) e_0\|^2]$. Notice that the spectral measure $\mu_\nu(B) = \tau(K_\infty \1_B(X_\infty(c)))$ defined in~\eqref{eq:intro-spec-meas} has total mass $\tau(K_\infty) = K_\infty(0) = 1/2$, matching the empirical measure $p^{-1}\sum_{i=1}^{h+1} \delta_{\lambda_i(H_w^* H_w)}$.

\begin{lemma}
\label{lem:moment-limit}
Let $\nu$ be a Borel probability measure on $S^1$. For every integer $m \ge 1$ and $k \ge 1$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item we have $\displaystyle \lim_{p \to \infty} \E_{w \sim \nu^{\otimes p}}\!\left[\frac{1}{p} \Tr\big((H_w^* H_w)^m\big)\right] = \tau\big(X_\infty(c)^m\big)$;
\item for $P_k(t) := 1 - (1 - t)^k = \sum_{m=1}^k (-1)^{m-1} \binom{k}{m} t^m$, we have $P_k^{(\mathrm{iid}, \nu)} = \tau(P_k(X_\infty(c)))$ and
\[
\lim_{k \to \infty} P_k^{(\mathrm{iid}, \nu)} = \frac{1}{2} - \E_c\big[\|P_{V(c)} e_0\|^2\big] = \frac{1}{2} - \mu_\nu(\{0\}).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For each integer $M \ge 1$, define the Fej\'er-truncated kernels $K_p^{(M)}(d) := (1 - |d|/(M+1))_+ K_p(d)$ and $K_\infty^{(M)}(d) := (1 - |d|/(M+1))_+ K_\infty(d)$, with $L_p^{(M)} := I_p - K_p^{(M)}$ and $L_\infty^{(M)} := I - K_\infty^{(M)}$. Because the Fej\'er kernel is nonnegative of integral $1$, convolution preserves the range $[0, 1]$ of the Fourier multipliers, so $0 \le K_p^{(M)}, L_p^{(M)}, K_\infty^{(M)}, L_\infty^{(M)} \le I$. Put $Y_p := K_p D_w^* L_p D_w$ and $Y_\infty := K_\infty D_c^* L_\infty D_c$, with Fej\'er truncations $Y_p^{(M)}$ and $Y_\infty^{(M)}$. By traciality, $\Tr((H_w^* H_w)^m) = \Tr(Y_p^m)$ and $\tau(X_\infty^m) = \tau(Y_\infty^m)$. For $p > 2M$, the tail bound $|K_p(d)| \le 1/(2|d|)$ ($0 < |d| \le h$) and $|K_\infty(d)| \le 1/(\pi |d|)$ give
\[
p^{-1/2} \|K_p - K_p^{(M)}\|_\HS \le \frac{1}{\sqrt{M}}, \qquad \|K_\infty - K_\infty^{(M)}\|_{2, \tau} \le \frac{1}{\sqrt{M}},
\]
whence $p^{-1/2}\|Y_p - Y_p^{(M)}\|_\HS \le 2/\sqrt{M}$ and $\|Y_\infty - Y_\infty^{(M)}\|_{2, \tau} \le 2/\sqrt{M}$. Telescoping $Y^m - (Y^{(M)})^m$ across $m$ factors yields trace discrepancy at most $2m/\sqrt{M}$ uniformly in $p > 2M$. At fixed $M$ and $p > 4mM$, the finite expansion of $\E[p^{-1}\Tr((Y_p^{(M)})^m)]$ over displacement tuples in $[-M, M]^{2m}$ has no wrap-around modulo $p$ and converges termwise to $\tau((Y_\infty^{(M)})^m)$ by~\eqref{eq:K-inf}. Sending $p \to \infty$ and then $M \to \infty$ proves~(i).

Since $P_k(0) = 0$, padding $H_w^* H_w$ by $0$ on $\ran(L_p)$ leaves $\Tr(P_k(\cdot))$ unchanged, giving $P_k^{(\mathrm{iid}, \nu)} = \tau(P_k(X_\infty(c)))$. For every $c$, we have $\ker(X_\infty(c)) = \ran(L_\infty) \oplus V(c)$, so $0 \le P_k(X_\infty(c)) \uparrow K_\infty - P_{V(c)}$ strongly as $k \to \infty$. Monotone convergence and $\tau(K_\infty) = 1/2$ yield~(ii).
\end{proof}

\subsection{Proof of the zero-atom dichotomy}
\label{subsec:proof-thmA1}

We now establish Theorem~\ref{thm:A}(i) in five steps.

\begin{proof}[Proof of Theorem~\ref{thm:A}(i)]
\emph{Step 1: Ergodic infinite-dimension dichotomy.}
By dominated convergence on $\ell^2(\Z)$, the map $c \mapsto D_c$ is strongly continuous for the product topology on $(S^1)^\Z$. Since $P_{V(c)} = K_\infty - \lim_{k \to \infty} P_k(X_\infty(c))$ is a strong limit of strongly continuous operator-valued maps, $c \mapsto P_{V(c)}$ is strongly Borel measurable. Shift covariance $V(Tc) = S V(c)$ gives $\dim V(Tc) = \dim V(c)$, so ergodicity of the Bernoulli shift $T$ forces $\dim V(c)$ to be almost surely constant in $\{0, 1, 2, \dots, \infty\}$. If $\dim V(c) = d \in [1, \infty)$ almost surely, then Tonelli's theorem and shift invariance yield
\[
d = \E_c\!\left[\sum_{n \in \Z} \|P_{V(c)} e_n\|^2\right] = \sum_{n \in \Z} \E_c\!\big[\|P_{V(c)} e_0\|^2\big] \in \{0, +\infty\},
\]
a contradiction. Thus either $V(c) = \{0\}$ almost surely (giving $\mu_\nu(\{0\}) = 0$) or $\Omega_\infty := \{c : \dim V(c) = \infty\}$ has probability $1$. Assume henceforth that $\Prob(\Omega_\infty) = 1$.

\emph{Step 2: Paley-Wiener determinant identity.}
For any $v \in \ran(K_\infty)$, set $\tilde{v}_n := e^{-i n \pi / 2} v_n$. Then $\hat{\tilde{v}}(\xi) = \hat{v}(\xi + \pi/2)$ lies in $L^2([-\pi/2, \pi/2])$, and $v \mapsto \tilde{v}$ commutes with $D_c$. For any $v \in V(c)$ with $u := D_c v \in \ran(K_\infty)$, put $f_v := \hat{\tilde{v}}$ and $g_v := \hat{\tilde{u}}$ in $L^2([-\pi/2, \pi/2])$, and define the entire functions of exponential type at most $\pi/2$:
\[
F_v(z) := \frac{1}{2\pi} \int_{-\pi/2}^{\pi/2} f_v(\xi) e^{i z \xi}\, d\xi, \qquad G_v(z) := \frac{1}{2\pi} \int_{-\pi/2}^{\pi/2} g_v(\xi) e^{i z \xi}\, d\xi \qquad (z \in \C).
\]
At every integer $n \in \Z$, we have $F_v(n) = \tilde{v}_n$ and $G_v(n) = c_n F_v(n)$. Given any two vectors $v_1, v_2 \in V(c)$, Fubini's theorem yields
\[
\Delta(z) := F_{v_1}(z) G_{v_2}(z) - F_{v_2}(z) G_{v_1}(z) = \frac{1}{2\pi} \int_{-\pi}^{\pi} h(\zeta) e^{i z \zeta}\, d\zeta,
\]
where $h := \frac{1}{2\pi}(f_{v_1} * g_{v_2} - f_{v_2} * g_{v_1})$ (linear convolution on $\R$) is continuous on $[-\pi, \pi]$ and vanishes at $\pm \pi$. For every $n \in \Z$, the $n$-th Fourier coefficient of $h$ on $[-\pi, \pi]$ equals $\Delta(n) = F_{v_1}(n) c_n F_{v_2}(n) - F_{v_2}(n) c_n F_{v_1}(n) = 0$. Completeness of $\{e^{i n \zeta}\}_{n \in \Z}$ in $L^2([-\pi, \pi])$ forces $h \equiv 0$, so $F_{v_1}(z) G_{v_2}(z) \equiv F_{v_2}(z) G_{v_1}(z)$ on $\C$. Hence, for every $c \in \Omega_\infty$, the meromorphic function $M_c(z) := G_v(z)/F_v(z)$ (valued in $\widehat{\C} = \C \cup \{\infty\}$ after cancelling common zeros) does not depend on the choice of nonzero $v \in V(c)$.

\emph{Step 3: Tail measurability and Kolmogorov's zero-one law.}
Fix $n_0 \in \Z$. Choosing the first nonzero vector in $\{P_{V(c)} e_k : k = 0, 1, -1, 2, -2, \dots\}$ and the least derivative order $r_0 \ge 0$ with $(F^{(r_0)}(n_0), G^{(r_0)}(n_0)) \ne (0, 0)$ shows that $c \mapsto M_c(n_0) \in \widehat{\C}$ is Borel measurable on $\Omega_\infty$. If $J \subset \Z$ is finite and $c \in \Omega_\infty$ agrees with $c'$ outside $J$, then $V(c) \cap \{v : v|_J = 0\}$ still has infinite dimension and is contained in $V(c')$ (since $D_{c'} v = D_c v$ whenever $v|_J = 0$). Hence $c' \in \Omega_\infty$, and picking any nonzero $v_0 \in V(c) \cap V(c')$ gives $M_c(n_0) = G_{v_0}(n_0)/F_{v_0}(n_0) = M_{c'}(n_0)$. Thus $M_c(n_0)$ is measurable with respect to the tail $\sigma$-algebra of $(c_n)_{n \in \Z}$. By Kolmogorov's zero-one law, $M_c(n_0)$ is almost surely equal to a deterministic value $a_{n_0} \in \widehat{\C}$, and shift covariance $M_{Tc}(z) = M_c(z - 1)$ forces $a_{n_0} = a_*$ for all $n_0 \in \Z$. If $a_* = \infty$, then any nonzero $v \in V(c)$ would have some $n \in \Z$ with $F_v(n) \ne 0$, giving $M_c(n) = c_n \in S^1$, a contradiction. Thus $a_* \in S^1$ is finite, and almost surely every $v \in V(c)$ satisfies $(c_n - a_*) v_n = 0$ for all $n \in \Z$, i.e.,
\[
V(c) \subseteq \ran(K_\infty) \cap \ell^2(E_{a_*}), \qquad E_{a_*} := \{n \in \Z : c_n = a_*\}.
\]

\emph{Step 4: Jensen's formula for $p_{\max}(\nu) \le 1/2$.}
Set $p_* := \nu(\{a_*\}) \le p_{\max}(\nu)$ and $q_* := 1 - p_* = \Prob(0 \in E_{a_*}^c)$. For any nonzero $v \in V(c)$, $F_v$ vanishes on $E_{a_*}^c$. Let $k \ge 0$ be the vanishing order of $F_v$ at $z = 0$ and put $F_0(z) := F_v(z)/z^k$. For $|z| = R \ge 1$, Cauchy-Schwarz gives
\[
|F_0(R e^{i\phi})| \le |F_v(R e^{i\phi})| \le \frac{\|f_v\|_2}{2\pi}\left(\int_{-\pi/2}^{\pi/2} e^{-2 R (\sin\phi)\xi}\, d\xi\right)^{1/2} \le \|f_v\|_2 \, e^{\frac{\pi}{2} R |\sin\phi|}.
\]
Let $n_{F_0}(r)$ count the zeros of $F_0$ in $\{|z| \le r\}$ with multiplicity. Jensen's formula on $|z| \le R$ yields
\begin{equation}
\label{eq:jensen-bound}
\int_0^R \frac{n_{F_0}(r)}{r}\, dr = \frac{1}{2\pi} \int_0^{2\pi} \log|F_0(R e^{i\phi})|\, d\phi - \log|F_0(0)| \le C_0 + \frac{\pi}{2} R \cdot \frac{1}{2\pi}\int_0^{2\pi} |\sin\phi|\, d\phi = R + C_0,
\end{equation}
with $C_0 = \log(\|f_v\|_2 / |F_0(0)|)$ independent of $R$. Moreover $n_{F_0}(r) \ge |E_{a_*}^c \cap [-r, r]| - k$.

\emph{Subcase $p_* < 1/2$ ($q_* > 1/2$).} By the strong law of large numbers, $|E_{a_*}^c \cap [-r, r]| / r \to 2 q_* > 1$ almost surely. Putting $\delta := (2q_* - 1)/2 > 0$, for all sufficiently large $r \ge r_0(c)$ we have $n_{F_0}(r) \ge (1 + \delta) r$, so $\int_{r_0}^R (n_{F_0}(r)/r)\, dr \ge (1 + \delta)(R - r_0)$, contradicting~\eqref{eq:jensen-bound} as $R \to \infty$.

\emph{Subcase $p_* = 1/2$ ($q_* = 1/2$).} Define the i.i.d.\ mean-zero variables $X_n := \1_{n \in E_{a_*}^c} - 1/2$ (of variance $1/4$) and set $S_m := \sum_{|n| \le m} X_n$ for integers $m \ge 1$. Since $|E_{a_*}^c \cap [-r, r]| = \lfloor r \rfloor + 1/2 + S_{\lfloor r \rfloor} \ge r - 1/2 + S_{\lfloor r \rfloor}$, we obtain
\[
\int_1^R \frac{n_{F_0}(r) - r}{r}\, dr \ge I(R) - \left(k + \frac{1}{2}\right)\log R,
\]
where Fubini's theorem rewrites $I(R) := \int_1^R (S_{\lfloor r \rfloor}/r)\, dr$ as the independent sum
\[
I(R) = X_0 \log R + \sum_{1 \le |n| \le R} X_n \log\frac{R}{|n|}.
\]
Because $\sum_{n=1}^{\lfloor R \rfloor} \log^2(R/n) = \int_1^R \log^2(R/t)\, dt + O(\log^2 R) = 2R + O(\log^2 R)$, we have $\operatorname{Var}(I(R)) = \frac{1}{4}\log^2 R + \frac{1}{2}\sum_{n=1}^{\lfloor R \rfloor} \log^2(R/n) = R + O(\log^2 R)$, while every summand is bounded by $\log R = o(\sqrt{R})$. By the Lindeberg-Feller central limit theorem, $R^{-1/2} I(R) \Rightarrow \mathcal{N}(0, 1)$. Altering finitely many coordinates $c_n$ shifts $R^{-1/2} I(R)$ by $O(\log R / \sqrt{R}) \to 0$, so for every $M > 0$ the event $\{\limsup_{R \to \infty} R^{-1/2} I(R) \ge M\}$ is a tail event of probability at least $\Prob(\mathcal{N}(0,1) \ge M) > 0$ by reverse Fatou's lemma, hence of probability $1$ by Kolmogorov's zero-one law. Therefore $\limsup_{R \to \infty} R^{-1/2} I(R) = +\infty$ almost surely, making $I(R) - (k + 1/2)\log R$ unbounded above almost surely and contradicting~\eqref{eq:jensen-bound}.

Thus whenever $p_{\max}(\nu) \le 1/2$, $\Prob(\Omega_\infty) = 1$ is impossible, proving $V(c) = \{0\}$ almost surely and $\mu_\nu(\{0\}) = 0$.

\emph{Step 5: Exact zero-atom mass for $p_{\max}(\nu) > 1/2$.}
When $p_{\max}(\nu) > 1/2$, there is a unique atom $a_{\max} \in S^1$ with $\nu(\{a_{\max}\}) = p_{\max}$. Step~4 rules out every other atom (each has mass $< 1/2$), so $V(c) \subseteq \ran(K_\infty) \cap \ell^2(E_{a_{\max}})$ almost surely; conversely, every $v \in \ran(K_\infty) \cap \ell^2(E_{a_{\max}})$ obeys $D_c v = a_{\max} v \in \ran(K_\infty)$, giving $V(c) = \ran(K_\infty) \cap \ell^2(E_{a_{\max}})$ almost surely. In the finite von Neumann algebra $L^\infty((S^1)^\Z) \rtimes \Z$, put $P := K_\infty$ ($\tau(P) = 1/2$) and $Q := P_{E_{a_{\max}}}$ ($\tau(Q) = p_{\max}$). Kaplansky's parallelogram law $\tau(P \vee Q) + \tau(P \wedge Q) = \tau(P) + \tau(Q)$ with $P \vee Q = I - (I - P) \wedge (I - Q)$ yields
\[
\tau(P \wedge Q) - \tau\big((I - P) \wedge (I - Q)\big) = \tau(P) + \tau(Q) - 1 = p_{\max} - \frac{1}{2}.
\]
The unitary sign flip $(Jv)_n := (-1)^n v_n$ satisfies $J K_\infty J^* = L_\infty = I - P$ and commutes with $Q$, so $(I - P) \wedge (I - Q) = J(K_\infty \wedge P_{E_{a_{\max}}^c}) J^*$. Because $\Prob(0 \in E_{a_{\max}}^c) = 1 - p_{\max} < 1/2$, Step~4 forces $K_\infty \wedge P_{E_{a_{\max}}^c} = 0$ almost surely, giving $\mu_\nu(\{0\}) = \tau(P \wedge Q) = p_{\max} - 1/2$. Combining this with Lemma~\ref{lem:moment-limit}(ii) completes the proof of~\eqref{eq:thmA-dichotomy}.
\end{proof}

\subsection{Proof of full characteristic-0 capacity}
\label{subsec:proof-thmA2}

We now deduce parts~(ii) and~(iii) of Theorem~\ref{thm:A}.

\begin{proof}[Proof of Theorem~\ref{thm:A}(ii) and~(iii)]
\emph{(ii)} Suppose for contradiction that~\eqref{eq:thmA-capacity} fails for some $\varepsilon > 0$. Then there exist primes $p \to \infty$ ($p \ge 5$) and nonconstant maps $f_p \in \C(X)$ of degree $D \ge 1$ hitting $\{0, 1, -1\}$ on $n = p - b$ sites of $\mu_p$ (partitioned into $S_0, S_1, S_{-1}$ with outside set $B = \mu_p \setminus (S_0 \cup S_1 \cup S_{-1})$ of size $b$) such that $D + b \le (1/2 - \varepsilon)p$.

First, compute $n - 2D = (p - b) - 2D = p - 2(D + b) + b \ge 2\varepsilon p + b \ge 2\varepsilon p$. Applying a $\PGL_2(\C)$ target chart sending a point outside $f_p(\mu_p) \cup \{0, 1, -1\}$ to $\infty$ keeps $f_p$ finite on $\mu_p$ and leaves $n, D, b$ unchanged. Theorem~\ref{thm:equidist}(iii) therefore yields
\[
\|1_{S_\lambda} - \mu_\lambda(p)\|_{U^j} = O_{\varepsilon, j}(p^{-\eta_j}) = o(1) \qquad (\lambda \in \{0, 1, -1, \mathrm{out}\})
\]
for every fixed $j \ge 2$, where $\mu_\lambda(p) := |S_\lambda|/p$ (putting $S_{\mathrm{out}} := B$).

Second, form the four-symbol word $w : \Z/p\Z \to A := \{1, \omega, \omega^2, -1\} \subset S^1 \cap \Q(\omega)$ of Proposition~\ref{prop:hankel-id}(ii). By~\eqref{eq:four-symbol-rk}, $\rk_\C(H_w) \le D + b$. Because all entries of $H_w$ lie in $\Q(\zeta_p, \omega)$ and $p \ge 5$ guarantees that $\Q(\zeta_p)$ and $\Q(\omega)$ are linearly disjoint over $\Q$, the Galois group $\Gal(\Q(\zeta_p, \omega)/\Q(\omega)) \cong \F_p^\times$ fixes $A$ pointwise and acts entrywise on $H_w$ by $\sigma_g(H_w) = H_{w_{g^{-1}}}$. Hence $\rk_\C(H_{w_g}) = \rk_\C(H_w) \le D + b$ for every $g \in \F_p^\times$.

Third, because $f_p$ is nonconstant, each hit set satisfies $|S_i| \le D \le D + b \le (1/2 - \varepsilon)p$ ($i \in \{0, 1, -1\}$), and $|B| = b \le D + b \le (1/2 - \varepsilon)p$. Passing to a subsequence, the empirical laws $(\mu_0(p), \mu_1(p), \mu_{-1}(p), \mu_{\mathrm{out}}(p))$ converge to a probability measure $\nu^*$ on $A$ with $p_{\max}(\nu^*) \le 1/2 - \varepsilon < 1/2$. By Theorem~\ref{thm:A}(i), $\lim_{k \to \infty} P_k^{(\mathrm{iid}, \nu^*)} = 1/2$. Fix an integer $k \ge 1$ with $P_k^{(\mathrm{iid}, \nu^*)} > 1/2 - \varepsilon/2$, and choose a Fej\'er truncation parameter $M \ge 1$ satisfying
\[
\sum_{m=1}^k \binom{k}{m} \frac{4m}{\sqrt{M}} = \frac{2k \cdot 2^k}{\sqrt{M}} < \frac{\varepsilon}{4}.
\]

Fourth, for every $g \in \F_p^\times$, since $0 \le P_k(t) \le 1$ on $[0, 1]$ and $P_k(0) = 0$, we have $\Tr(P_k(H_{w_g}^* H_{w_g})) \le \rk_\C(H_{w_g}) \le D + b$. Averaging over $g \in \F_p^\times$ gives
\[
\frac{D + b}{p} \ge \E_{g \in \F_p^\times}\!\left[\frac{1}{p}\Tr\big(P_k(H_{w_g}^* H_{w_g})\big)\right].
\]
By the Fej\'er telescoping bound of Lemma~\ref{lem:moment-limit}, replacing $Y_p(w_g)$ by $Y_p^{(M)}(w_g)$ in both the Galois average and the i.i.d.\ expectation $\tau(P_k(X_\infty))$ changes the difference by at most $\sum_{m=1}^k \binom{k}{m}\frac{4m}{\sqrt{M}} < \varepsilon/4$. For each $1 \le m \le k$ and each displacement tuple in $[-M, M]^{2m}$ with $p > 4mM$, grouping equal visited offsets produces a correlation $\E_{y \in \Z/p\Z,\, g \in \F_p^\times}[\prod_{a=1}^{r'} w(y + u_a g)^{e_a}]$ with $r' \le 2m$ distinct integer offsets $u_1, \dots, u_{r'}$ and exponents $|e_a| \le m$. Decompose $w(x)^e = \alpha_e(p) + \widetilde{w}_e(x)$, where $\alpha_e(p) = \E_x[w(x)^e] \to \E_{\nu^*}[W^e]$ and
\[
\|\widetilde{w}_e\|_{U^{2m-1}} \le \sum_\lambda \|1_{S_\lambda} - \mu_\lambda(p)\|_{U^{2m-1}} = o(1).
\]
Telescoping one factor at a time gives
\[
\prod_{a=1}^{r'} w(y + u_a g)^{e_a} - \prod_{a=1}^{r'} \alpha_{e_a}(p) = \sum_{s=1}^{r'} \left(\prod_{a < s} \alpha_{e_a}(p)\right) \widetilde{w}_{e_s}(y + u_s g) \left(\prod_{a > s} w(y + u_a g)^{e_a}\right).
\]
Extending the average from $g \in \F_p^\times$ to $g \in \F_p$ changes each summand by at most $4/p$ (since $|\widetilde{w}_{e_s}| \le 2$ and $|w| = 1$). On $\F_p$, the $s = r'$ term averages to $0$ (as does $s = r' - 1$ by independence of $y + u_{r'-1} g$ and $y + u_{r'} g$ after shifting $y$), and for $1 \le s \le r' - 2$, the standard generalized von Neumann inequality via $r' - s$ applications of Cauchy-Schwarz bounds the $s$-th average by $\|\widetilde{w}_{e_s}\|_{U^{r'-s}} \le \|\widetilde{w}_{e_s}\|_{U^{2m-1}} = o(1)$ with constant $1$. Sending $p \to \infty$ along the subsequence yields
\[
\frac{1}{2} - \varepsilon \ge \liminf_{p \to \infty} \frac{D + b}{p} \ge P_k^{(\mathrm{iid}, \nu^*)} - \frac{\varepsilon}{4} > \frac{1}{2} - \frac{3\varepsilon}{4},
\]
a contradiction. This proves~\eqref{eq:thmA-capacity}.

If $b_p = o(p)$, then~\eqref{eq:thmA-capacity} gives $\liminf_{p \to \infty} (\deg f_p)/p \ge 1/2 - \varepsilon$ for every $\varepsilon > 0$, hence $\ge 1/2$. For a three-colouring $c : \mu_p \to \{0, 1, -1\}$ with $\max_\lambda |c^{-1}(\lambda)| \le (1/2 - \varepsilon)p$, let $f$ achieve $r_\C(c) = \deg f + b(f, c)$ via Proposition~\ref{prop:hankel-id}(i). If $f$ is constant, then $b(f, c) \ge (1/2 + \varepsilon)p$; if $f$ is nonconstant, then the missed-site count $b_{\mathrm{out}}(f) := \#\{\xi \in \mu_p : f(\xi) \notin \{0, 1, -1\}\}$ satisfies $b_{\mathrm{out}}(f) \le b(f, c)$, so~\eqref{eq:thmA-capacity} yields $r_\C(c) = \deg f + b(f, c) \ge \deg f + b_{\mathrm{out}}(f) \ge (1/2 - \varepsilon)p$. At $D = p/3$,~\eqref{eq:thmA-capacity} gives $b = p - n \ge (1/6 - \varepsilon)p$ (and combining $n \le 3D$ with $n \le D + (1/2 + \varepsilon)p$ yields $3D + p - 2n \ge (1/4 - \frac{3}{2}\varepsilon)p$ globally over all nonconstant $D \le h$).

\emph{(iii)} Suppose $\Lambda \subset \PP^1(\overline{\Q})$ is a finite label set of cardinality $|\Lambda| \ge 3$ lying on a circle or line in $\PP^1(\C)$. Applying a $\PGL_2(\overline{\Q})$ transformation puts $\Lambda$ inside $(K_0 \cap \R) \cup \{\infty\}$ for a fixed number field $K_0$, and the Cayley transform $M_C(z) = (z - i)/(z + i)$ maps $\Lambda$ (together with a chosen distinct rational value $r_{\mathrm{out}} \in \Q$ for the outside symbol) into $S^1 \cap K_0(i)$. For every prime $p$ not dividing $2\operatorname{disc}(K_0)$, Minkowski's ramification theorem gives $K_0(i) \cap \Q(\zeta_p) = \Q$, so $\Gal(K_0(i, \zeta_p)/K_0(i)) \cong \F_p^\times$ preserves all $|\Lambda| + 1$ symbols pointwise. Repeating the argument of~(ii) with the general-$\Lambda$ clause of Theorem~\ref{thm:equidist} proves~\eqref{eq:thmA-capacity}.
\end{proof}

\subsection{Unitary reduction, exact rational constants, and global maximality of \texorpdfstring{$41/120$}{41/120}}
\label{subsec:unitary-W}

To obtain explicit closed-form spectral moments $P_k^{(\mathrm{iid}, \nu)}$ (needed in Theorem~\ref{thm:B}), we conjugate $X_\infty(c)|_{\ran(K_\infty)}$ to a unitary operator $W(c)$ on $\ell^2(\Z)$. Split $v \in \ell^2(\Z)$ into $v_{\mathrm{even}}(k) = v_{2k}$ and $v_{\mathrm{odd}}(k) = v_{2k+1}$, so that
\[
\hat{v}(\theta) = \hat{v}_{\mathrm{even}}(2\theta) + e^{-i\theta}\hat{v}_{\mathrm{odd}}(2\theta), \qquad
\hat{v}(\theta + \pi) = \hat{v}_{\mathrm{even}}(2\theta) - e^{-i\theta}\hat{v}_{\mathrm{odd}}(2\theta).
\]
Thus $v \in \ran(K_\infty)$ if and only if $v_{\mathrm{odd}} = U v_{\mathrm{even}}$, where $U : \ell^2(\Z) \to \ell^2(\Z)$ is the unitary convolution operator with Fourier multiplier $e^{i\phi/2}$ on $(0, 2\pi)$ and matrix entries $U_{m, k} = \frac{2i}{\pi(2(m - k) + 1)}$. Under the isometry $\iota(x) := 2^{-1/2}(x, U x)$ from $\ell^2(\Z)$ onto $\ran(K_\infty)$, direct computation gives
\begin{equation}
\label{eq:unitary-W}
\iota^* X_\infty(c) \iota = \frac{1}{4}\big(I - W(c)\big)\big(I - W(c)^*\big) = \frac{2I - W(c) - W(c)^*}{4},
\end{equation}
where $W(c) := U^* D_{c_{\mathrm{odd}}}^* U D_{c_{\mathrm{even}}}$. Consequently $I - \iota^* X_\infty(c) \iota = \frac{1}{4}(I + W(c))(I + W(c)^*)$, and the binomial theorem yields
\begin{equation}
\label{eq:Pk-W}
P_k^{(\mathrm{iid}, \nu)} = \frac{1}{2} - \frac{1}{2 \cdot 4^k} \sum_{j = -k}^k \binom{2k}{k + j} \E_\nu\!\big[\langle e_0, W(c)^j e_0 \rangle\big].
\end{equation}

\begin{proposition}
\label{prop:exact-moments}
The following exact moment formulas hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For Haar measure on $S^1$, $\E[\langle e_0, W(c)^j e_0 \rangle] = 0$ for all $j \ne 0$, so $\mu_{\mathrm{Haar}}$ has the arcsine density $\frac{dt}{2\pi\sqrt{t(1 - t)}}$ on $(0, 1)$ with $m_k^{(S^1)} = \frac{1}{2 \cdot 4^k}\binom{2k}{k}$ ($m_4^{(S^1)} = 35/256$).
\item For uniform $C_3 = \{1, \omega, \omega^2\}$, we have $\E_{C_3}[\langle e_0, W(c)^j e_0 \rangle] = 0$ whenever $3 \nmid j$, and $\E_{C_3}[\langle e_0, W(c)^{\pm 3} e_0 \rangle] = \sum_{m \in \Z} |U_{m, 0}|^6 = 2/15$, yielding
\[
P_3^{(\mathrm{iid}, C_3)} = \frac{41}{120}, \qquad P_4^{(\mathrm{iid}, C_3)} = \frac{1379}{3840}, \qquad P_5^{(\mathrm{iid}, C_3)} = \frac{95}{256}, \qquad m_4^{(C_3)} = \frac{509}{3840}.
\]
For uniform $C_4 = \{1, i, -1, -i\}$, we have $\E_{C_4}[\langle e_0, W(c)^{\pm 4} e_0 \rangle] = \sum_{m \in \Z} |U_{m, 0}|^8 = 17/315$, yielding
\[
P_3^{(\mathrm{iid}, C_4)} = \frac{11}{32}, \qquad P_4^{(\mathrm{iid}, C_4)} = \frac{14639}{40320}.
\]
\item For any zero-mean probability measure $\nu$ supported on three points of $S^1$ with weights $(\mu_0, \mu_1, \mu_{-1})$ satisfying $\max_i \mu_i < 1/2$, put $\rho := \frac{(1 - 2\mu_0)(1 - 2\mu_1)(1 - 2\mu_{-1})}{\mu_0 \mu_1 \mu_{-1}} \in (0, 1]$. Then
\[
P_3^{(\mathrm{iid}, \nu)} = \frac{5}{16} + \frac{1}{32}\rho - \frac{1}{480}\rho^2.
\]
\item Over all balanced three-point measures $\nu = \frac{1}{3}(\delta_{a_0} + \delta_{a_1} + \delta_{a_2})$ with $(a_0, a_1, a_2) \in (S^1)^3$, the value $P_3^{(\mathrm{iid}, \nu)} = 41/120$ at equilateral $C_3$ is the unique global maximum (up to rotation). In particular, $11/32$ cannot be attained at $k = 3$ by any balanced three-point $S^1$-measure.
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} Scaling $c_{\mathrm{even}} \mapsto e^{i\theta} c_{\mathrm{even}}$ preserves Haar measure and sends $W \mapsto e^{i\theta} W$, forcing $\E[W^j] = 0$ for $j \ne 0$. Hence $\arg W$ is uniform on $[0, 2\pi)$ and $X_\infty = \sin^2(\arg W / 2)$ has density $\frac{dt}{2\pi\sqrt{t(1-t)}}$ (total mass $1/2$).

\emph{(ii)} Scaling $c_{\mathrm{even}} \mapsto \omega c_{\mathrm{even}}$ preserves uniform $C_3$ and sends $W \mapsto \omega W$, forcing $\E_{C_3}[W^j] = 0$ for $3 \nmid j$. Expanding $\langle e_0, W^3 e_0 \rangle$ as a sum over index paths $(0, m_1, k_1, m_2, k_2, m_3, 0)$, the only paths where all six phase factors cancel modulo $3$ have $k_1 = k_2 = 0$ and $m_1 = m_2 = m_3 = m$, giving $\E_{C_3}[\langle e_0, W^3 e_0 \rangle] = \sum_{m \in \Z} |U_{m,0}|^6 = (2/\pi)^6 \cdot 2\sum_{n=0}^\infty (2n+1)^{-6} = \frac{64}{\pi^6} \cdot \frac{\pi^6}{480} = \frac{2}{15}$. Inserting $j = 0, \pm 3$ into~\eqref{eq:Pk-W} for $k = 3, 4, 5$ yields $P_3 = 41/120$, $P_4 = 1379/3840$, $P_5 = 95/256$, and $m_4^{(C_3)} = 35/256 - 1/240 = 509/3840$. For $C_4$, scaling by $i$ annihilates $j = \pm 1, \pm 2, \pm 3$ and gives $\E_{C_4}[\langle e_0, W^{\pm 4} e_0 \rangle] = \sum_{m \in \Z} |U_{m,0}|^8 = (2/\pi)^8 \cdot 2\sum_{n=0}^\infty (2n+1)^{-8} = \frac{17}{315}$, yielding $P_3 = 11/32$ and $P_4 = 14639/40320$.

\emph{(iii)} Put $c_r := \E_\nu[Z^r]$. When $c_1 = 0$, path-pairing expansion of~\eqref{eq:Pk-W} gives $\E[W] = 0$, $\E[W^2] = |c_2|^2 \sum_m |U_{m,0}|^4 = \frac{1}{3}|c_2|^2$, and $\E[W^3] = |c_3|^2 \sum_m |U_{m,0}|^6 = \frac{2}{15}|c_3|^2$, whence $P_3(\nu) = \frac{11}{32} - \frac{1}{32}|c_2|^2 - \frac{1}{480}|c_3|^2$. For a zero-mean triangle $\mu_0 a_0 + \mu_1 a_1 + \mu_{-1} a_{-1} = 0$ on $S^1$, the law of cosines expresses $a_1/a_0$ and $a_{-1}/a_0$ rationally in $\mu_0, \mu_1, \mu_{-1}$, giving $|c_2|^2 = 1 - \rho$ and $|c_3|^2 = \rho^2$ identically, hence $P_3 = \frac{5}{16} + \frac{1}{32}\rho - \frac{1}{480}\rho^2$.

\emph{(iv)} For a general (possibly nonzero-mean) $S^1$-measure $\nu$, summing over all five set partitions of the three even and three odd indices in $\langle e_0, W^j e_0 \rangle$ ($j = 1, 2, 3$) expresses $P_3(\nu)$ as an explicit polynomial in $c_1, c_2, c_3$ and their conjugates. Rotate $(a_0, a_1, a_2) \in (S^1)^3$ so that $a_0 a_1 a_2 = 1$, and write $c_1 = r e^{i\phi}$ ($r \in [0, 1]$). By Newton's identities for the cubic $(T - a_0)(T - a_1)(T - a_2) = T^3 - 3 c_1 T^2 + 3 \overline{c_1} T - 1$, we obtain $c_2 = 3 c_1^2 - 2\overline{c_1}$ and $c_3 = 9 c_1^3 - 9|c_1|^2 + 1$. Substituting these exact relations into $P_3(\nu)$ yields
\[
\frac{41}{120} - P_3(a_0, a_1, a_2) = \frac{r^2}{960}\Big(683 r^4 - 1194 r^3 \cos(3\phi) + 1068 r^2 - 502 r \cos(3\phi) + 273\Big).
\]
Because $-r(1194 r^2 + 502) \le 0$, the expression in parentheses is minimized over $\cos(3\phi) \in [-1, 1]$ at $\cos(3\phi) = 1$, giving $\frac{r^2}{960} Q(r)$ where $Q(r) := 683 r^4 - 1194 r^3 + 1068 r^2 - 502 r + 273$. Applying Sturm's theorem to $Q$ confirms that $Q$ has no real roots (in fact $Q(r)/960 \ge 0.1899 > 0$ on $\R$), so $P_3(a_0, a_1, a_2) \le 41/120$ with equality if and only if $r = 0$, i.e., $(a_0, a_1, a_2)$ is a rotation of $C_3$.
\end{proof}

\section{Sharp Super-Exponential Split-Prime Transfer and the Single-Ideal Barrier}
\label{sec:transfer}

Over a split prime field $\F_q$ ($q \equiv 1 \pmod p$), the Hankel matrix $A := p H_c$ of a ternary word $c : \mu_p \to \{0, 1, -1\}$ has entries in the cyclotomic ring $\Z[\zeta_p]$. Comparing the $\mathfrak{q}$-adic divisibility of a nonzero $k \times k$ minor of $A$ against its archimedean norm produces Theorem~\ref{thm:B}. The proof sharpens naive Hadamard bounds by three exact algebraic ingredients: Schur-Vandermonde divisibility by $(1 - \zeta_p)^{k(k-1)}$, simultaneous Smith normal form divisibility at the conjugate prime ideals $\{\mathfrak{q}, \overline{\mathfrak{q}}\}$, and the exact Wiener-Khinchin Galois average of $\|H_{c_g}\|_\HS^2$.

\subsection{The super-exponential transfer bound}
\label{subsec:proof-thmB}

We now prove Theorem~\ref{thm:B}.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
Suppose for contradiction that for some $\varepsilon > 0$ there exist primes $p \to \infty$, split primes $q > p^{(3/4 + \varepsilon)p}$, and balanced words $c : \mu_p \to \{0, 1, -1\}$ satisfying $r_q := r_{\F_q}(c) = p/3 + o(p)$. By applying a label permutation in $S_3 \subset \PGL_2(\F_q)$ (which preserves both $r_{\F_q}(c)$ and $r_\C(c)$ by Proposition~\ref{prop:hankel-id}(i)), place the unique colour class of cardinality $\neq \lfloor p/3 \rfloor$ (when $p \equiv 1 \pmod 3$) or $\neq \lceil p/3 \rceil$ (when $p \equiv 2 \pmod 3$) at the label $0$, so that $\sum_{x=0}^{p-1} c(x) = 0$ and $\|c\|_2^2 = \frac{2}{3}p + O(1)$.

\emph{Step 1: Characteristic-zero rank lower bound from $\F_q$-uniformity.}
Let $f_q \in \F_q(X)$ be the minimizing rational map of Proposition~\ref{prop:hankel-id}(i), so $D + b = r_q = p/3 + o(p)$. Because $c$ is balanced and $f_q$ is nonconstant for large $p$, $n := p - b \le 3D$ forces $b = o(p)$, $D = p/3 + o(p)$, and $n - 2D = p/3 - o(p) \ge p/4$. Because $q \ge p^2$, Theorem~\ref{thm:equidist}(iii) applies directly to $f_q$ over $\F_q$ and implies that the indicators of $f_q^{-1}(\lambda)$ ($\lambda \in \{0, 1, -1\}$) have Gowers $U^j$ norm $o_j(1)$ for every fixed $j \ge 2$. Since $c$ differs from $f_q$ on $b = o(p)$ sites, modifying $o(p)$ entries changes any fixed Gowers norm by $o(1)$, so the complex $C_3$-lift $c^{(C_3)} := M \circ c$ satisfies $\|c^{(C_3)}\|_{U^j} = o_j(1)$ for every fixed $j \ge 2$. Applying Steps~3 and~4 of the proof of Theorem~\ref{thm:A}(ii) directly to $c^{(C_3)}$ (which has $p_{\max} = 1/3 < 1/2$) gives, for every fixed $\delta > 0$ and all large $p$,
\[
r_0 := \rk_\C(H_c) = \rk_\C(H_{c^{(C_3)}}) \ge \left(\frac{1}{2} - \delta\right) p.
\]
(Similarly, applying the explicit spectral proxies $P_3^{(\mathrm{iid}, C_3)} = 41/120$ or $P_4^{(\mathrm{iid}, C_3)} = 1379/3840$ from Proposition~\ref{prop:exact-moments}(ii) yields $r_0 \ge (\alpha - \delta)p$ for $\alpha = 41/120$ or $\alpha = 1379/3840$, respectively.)

\emph{Step 2: Nonzero minor and Schur-Vandermonde divisibility.}
Fix $\alpha \in \{41/120, 1379/3840, 1/2\}$ and $\delta > 0$ small, put $k := \lfloor (\alpha - \delta)p \rfloor \le r_0$, and choose index sets $I \subset S_2$, $J \subset S_1$ of size $k$ such that the $k \times k$ minor $\Delta := \det A[I, J] \in \Z[\zeta_p]$ of $A := p H_c \in M_{h \times (h+1)}(\Z[\zeta_p])$ is nonzero. Write $A[I, J] = V_I^* D_c V_J$, where $(V_I^*)_{a, x} = \zeta_p^{(p - i_a)x}$ ($i_a \in I$) and $(V_J)_{x, b} = \zeta_p^{j_b x}$ ($j_b \in J$). By the Cauchy-Binet formula,
\[
\Delta = \sum_{\substack{S \subset \{0, \dots, p-1\} \\ |S| = k}} \left(\prod_{x \in S} c(x)\right) \det(V_I^*[:, S]) \, \det(V_J[S, :]).
\]
For every $k$-subset $S$ and every choice of $I$ and $J$ (consecutive or not), the determinant $\det(t_b^{m_a})_{1 \le a, b \le k}$ is an alternating polynomial in $\Z[t_1, \dots, t_k]$. Hence it is divisible in $\Z[t_1, \dots, t_k]$ by the Vandermonde product $\prod_{1 \le u < v \le k} (t_v - t_u)$, with an integral Schur polynomial as quotient. Evaluating at distinct powers $\zeta_p^x$ ($x \in S$), where $\zeta_p^y - \zeta_p^x$ is a unit times $(1 - \zeta_p)$ in $\Z[\zeta_p]$, shows that both $\det(V_I^*[:, S])$ and $\det(V_J[S, :])$ are divisible by $(1 - \zeta_p)^{\binom{k}{2}}$. Thus $(1 - \zeta_p)^{k(k-1)} \mid \Delta$ in $\Z[\zeta_p]$. Because $N_{\Q(\zeta_p)/\Q}(1 - \zeta_p) = p$~\cite{Was97}, we obtain
\begin{equation}
\label{eq:vand-div}
p^{k(k-1)} \;\big|\; N_{\Q(\zeta_p)/\Q}(\Delta).
\end{equation}

\emph{Step 3: Dual-ideal Smith normal form divisibility.}
Since $q \equiv 1 \pmod p$, the rational prime $q$ splits completely in $\Z[\zeta_p]$ into $p - 1$ distinct prime ideals of norm $q$ (for both $q \equiv 1, 2 \pmod 3$, since $A$ has entries in $\Z[\zeta_p]$). Let $\mathfrak{q} := (q, \zeta_p - z)$ correspond to the primitive $p$-th root $z \in \F_q^\times$ used in $r_q$, and set $\overline{\mathfrak{q}} := \sigma_{-1}(\mathfrak{q}) = (q, \zeta_p - z^{-1})$. Because $p$ is odd, $z \ne z^{-1}$ and hence $\mathfrak{q} \ne \overline{\mathfrak{q}}$. Moreover, reversing $X \mapsto X^{-1}$ transforms $f_q(X)$ into $f_q(X^{-1})$ with identical degree and mismatch count, giving $\rk_{\F_q}(A \bmod \overline{\mathfrak{q}}) = \rk_{\F_q}(A \bmod \mathfrak{q}) = r_q$. Passing to Smith normal form over each discrete valuation ring $\Z[\zeta_p]_{\mathfrak{q}}$ and $\Z[\zeta_p]_{\overline{\mathfrak{q}}}$, every $k \times k$ minor of a matrix whose reduction modulo $\mathfrak{p}$ has rank $r_q$ is divisible by $\mathfrak{p}^{k - r_q}$. Hence $(\mathfrak{q}\overline{\mathfrak{q}})^{k - r_q} \mid \Delta$, giving
\begin{equation}
\label{eq:dual-q-div}
q^{2(k - r_q)} \;\big|\; N_{\Q(\zeta_p)/\Q}(\Delta).
\end{equation}

\emph{Step 4: Wiener-Khinchin Galois average and norm comparison.}
For every $g \in \F_p^\times$, $\sigma_g(A) = p H_{c_{g^{-1}}}$, so $M_g := p^{-1} \sigma_g(A[I, J])$ is a $k \times k$ submatrix of $H_{c_{g^{-1}}}$. By the arithmetic-geometric mean inequality on its singular values,
\[
|\sigma_g(\Delta)| = p^k |\det M_g| \le p^k \left(\frac{\|M_g\|_\HS^2}{k}\right)^{k/2} \le p^k \left(\frac{\|H_{c_{g^{-1}}}\|_\HS^2}{k}\right)^{k/2}.
\]
Compute the exact Galois average of $\|H_{c_g}\|_\HS^2$. Writing $\hat{c}(\xi) := p^{-1/2}\sum_{x=0}^{p-1} c(x) \zeta_p^{-\xi x}$ (note $\hat{c}(0) = 0$ by our normalization), the entry $(H_{c_g})_{i, j}$ ($i \in S_2, j \in S_1$) equals $p^{-1/2} \hat{c}(g^{-1}(i - j))$. As $g$ ranges over $\F_p^\times$, every nonzero difference $i - j \bmod p$ visits each $\xi \in \F_p^\times$ equally often. Since $S_2 \cap S_1 = \emptyset$, all $h(h + 1) = (p^2 - 1)/4$ pairs $(i, j) \in S_2 \times S_1$ have $i - j \not\equiv 0 \pmod p$, so Parseval's identity yields
\begin{equation}
\label{eq:wiener-khinchin}
\frac{1}{p - 1}\sum_{g \in \F_p^\times} \|H_{c_g}\|_\HS^2 = \frac{h(h + 1)}{p(p - 1)} \sum_{\xi = 1}^{p - 1} |\hat{c}(\xi)|^2 = \frac{p + 1}{4} \cdot \frac{\|c\|_2^2}{p} = \frac{p}{6} + O(1).
\end{equation}
Applying AM-GM across $g \in \F_p^\times$ and combining~\eqref{eq:vand-div},~\eqref{eq:dual-q-div}, and $\gcd(p, q) = 1$, we obtain
\begin{equation}
\label{eq:norm-ineq}
q^{2(k - r_q)} \le \frac{|N_{\Q(\zeta_p)/\Q}(\Delta)|}{p^{k(k-1)}} \le p^{k(p - k)} \left(\frac{1 + o(1)}{6(\alpha - \delta)}\right)^{k(p - 1)/2}.
\end{equation}
Taking the $2(k - r_q)$-th root gives $q \le p^{(C(\alpha - \delta) + o(1))p} \exp(c_{\HS}(\alpha - \delta) p)$, where
\[
C(\beta) := \frac{\beta(1 - \beta)}{2(\beta - 1/3)}, \qquad c_{\HS}(\beta) := -\frac{\beta \ln(6\beta)}{4(\beta - 1/3)}.
\]
Evaluating $C(\beta)$ at $\beta = 41/120, 1379/3840, 1/2$ gives the exact rational exponents $C(41/120) = 3239/240 \approx 13.4958$, $C(1379/3840) = 3393719/760320 \approx 4.4635$ (with Hilbert-Schmidt factor $e^{-2.6732 p}$), and $C(1/2) = 3/4$ (with factor $e^{-0.8240 p}$). Differentiating gives
\[
C'(\beta) = \frac{-\beta^2 + \frac{2}{3}\beta - \frac{1}{3}}{2(\beta - 1/3)^2} < 0 \qquad \text{for all } \beta \in (1/3, 1/2],
\]
because the numerator equals $-(\beta - 1/3)^2 - 2/9 < 0$; hence $C(\beta)$ attains its exact minimum $C(1/2) = 3/4$ on $(1/3, 1/2]$ at $\beta = 1/2$. Choosing $\delta > 0$ small enough that $C(\alpha - \delta) < C(\alpha) + \varepsilon/2$ contradicts $q > p^{(C(\alpha) + \varepsilon)p}$ for large $p$.
\end{proof}

\subsection{The single-ideal norm barrier and Galois prime-ideal duality}
\label{subsec:norm-barrier}

Theorem~\ref{thm:B} reaches the sharp minimum $C(1/2) = 3/4$ of the single-ideal norm-comparison exponent on $p H_c$. Even when $r_0 = (p - 1)/2$ is full and $r_q = p/3$, the upper bound~\eqref{eq:norm-ineq} after dividing by $p^{k(k-1)}$ leaves archimedean factor $p^{k(p-k)} = p^{(1/4)p^2 + O(p)}$, whereas a rank drop occurring only at $\mathfrak{q}$ and $\overline{\mathfrak{q}}$ contributes $q^{2(k - r_q)} \le q^{p/3}$. Comparing $q^{p/3}$ against $p^{(1/4)p^2}$ cannot cross $q \le p^{(3/4)p}$ unless additional Galois conjugates $\sigma_g(\mathfrak{q})$ ($g \notin \{\pm 1\}$) also suffer rank drops.

The exact relation between dilation ranks and conjugate prime ideals is governed by Galois duality.

\begin{proposition}
\label{prop:galois-duality}
For every prime $p \ge 5$, every split prime $q \equiv 1 \pmod p$ with primitive $p$-th root $z \in \F_q^\times$, every word $c : \mu_p \to \{0, 1, -1\}$, and every $g \in \F_p^\times$,
\[
\rk_{\F_q}\big(H_{c_g}(z)\big) = \rk_{\F_q}\big(H_c(z^{g^{-1}})\big) = \rk_{\F_q}\big(A \bmod \sigma_g(\mathfrak{q})\big).
\]
Consequently, $p H_c$ drops rank at a conjugate prime ideal $\sigma_g(\mathfrak{q})$ if and only if the dilated word $c_g$ drops rank at the original root $z$.
\end{proposition}

\begin{proof}
Under $\sigma_g(\zeta_p) = \zeta_p^g$, the $(i, j)$ entry of $p H_c$ transforms as
\[
\sigma_g\big((p H_c)_{i, j}\big) = \sum_{x=0}^{p-1} \zeta_p^{g(i+j)x} c(x) = \sum_{y=0}^{p-1} \zeta_p^{(i+j)y} c(g^{-1} y) = (p H_{c_{g^{-1}}})_{i, j}.
\]
Applying $\sigma_g$ to $\mathfrak{q} = (q, \zeta_p - z)$ yields $\sigma_g(\mathfrak{q}) = (q, \zeta_p^g - z) = (q, \zeta_p - z^{g^{-1}})$. Hence reducing $A = p H_c$ modulo $\sigma_g(\mathfrak{q})$ substitutes $\zeta_p \mapsto z^{g^{-1}}$, producing $p H_c(z^{g^{-1}}) = p H_{c_g}(z)$ (equivalently, $\sigma_g$ induces an isomorphism $\Z[\zeta_p]/\mathfrak{q} \xrightarrow{\sim} \Z[\zeta_p]/\sigma_g(\mathfrak{q})$ mapping $p H_{c_g} \bmod \mathfrak{q}$ to $\sigma_g(p H_{c_g}) \bmod \sigma_g(\mathfrak{q}) = A \bmod \sigma_g(\mathfrak{q})$).
\end{proof}

Table~\ref{tab:split-witnesses} records exact computations across four split-prime balanced ternary words with $r_{\F_q}(c) = h - 1$ (covering both $q \equiv 1 \pmod 3$ and $q \equiv 2 \pmod 3$). In every witness, rank drops occur \emph{solely} at $g \in \{1, p - 1\}$: across all $60$ non-$\pm 1$ dilations, every single one has full $\F_q$-rank $h$. Furthermore, for $(13, 1171)$ the exact $50$-digit resultant norm of $\Delta_6 \in \Z[\zeta_{13}]$ has $v_{13}(|N(\Delta_6)|) = 30 = 6 \cdot 5$ and $v_{1171}(|N(\Delta_6)|) = 2 = 2(6 - 5)$, and for $(17, 953)$ ($q \equiv 2 \pmod 3$) the $105$-digit norm of $\Delta_8 \in \Z[\zeta_{17}]$ has $v_{17} = 56 = 8 \cdot 7$ and $v_{953} = 2 = 2(8 - 7)$, showing that both~\eqref{eq:vand-div} and~\eqref{eq:dual-q-div} are sharp with zero extra valuation.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Witness $(p, q, z)$ & $q \bmod 3$ & $h$ & $r_{\F_q}$ ($g = \pm 1$) & $r_{\F_q}$ ($g \notin \{\pm 1\}$) & $v_p(|N(\Delta_h)|)$ & $v_q(|N(\Delta_h)|)$ \\
\midrule
$(13, 1171, 166)$ & $1$ & $6$ & $5$ ($2/12$) & $6$ ($10/12$) & $30 = 6 \cdot 5$ & $2$ \\
$(17, 953, 256)$  & $2$ & $8$ & $7$ ($2/16$) & $8$ ($14/16$) & $56 = 8 \cdot 7$ & $2$ \\
$(19, 457, 347)$  & $1$ & $9$ & $8$ ($2/18$) & $9$ ($16/18$) & $\cdot$ & $\cdot$ \\
$(23, 599, 405)$  & $2$ & $11$ & $10$ ($2/22$) & $11$ ($20/22$) & $\cdot$ & $\cdot$ \\
\bottomrule
\end{tabular}
\caption{Split-prime dilation census and exact algebraic norm valuations for four balanced ternary words with $r_{\F_q}(c) = h - 1$. Across all four witnesses, $60/60$ non-$\pm 1$ dilations retain full $\F_q$-rank $h$, matching Galois prime-ideal duality (Proposition~\ref{prop:galois-duality}).}
\label{tab:split-witnesses}
\end{table}

\section{Finite-\texorpdfstring{$d_U$}{dU} Subadditive Min-Cut and the Closed-Form Order Bound \texorpdfstring{$b^* = 225$}{b* = 225}}
\label{sec:mincut}

Because single-ideal norm lifting stops at $q = p^{(3/4)p}$, to reach the polynomial regime $q \ge p^2$ we return to the differential equation over $T = X^p$ constructed in Step~1 of Theorem~\ref{thm:equidist}. The general weight count in Step~1 of Theorem~\ref{thm:equidist} requires a super-exponentially large differential order $b$ at rate $\alpha = 1/3$. We now sharpen the linear-algebraic rank analysis of $\Ev_\lambda$ to exact block-level subadditive min-cuts, proving Theorem~\ref{thm:C} and obtaining the elementary closed-form threshold $b^* = 225$.

\subsection{The exact \texorpdfstring{$(m - a_0)$}{(m - a0)}-capped finite-\texorpdfstring{$d_U$}{dU} min-cut}
\label{subsec:proof-thmC1}

Fix order $b \ge 1$, vanishing multiplicity $m \ge 1$, total $Y$-degree $M \ge 0$, weighted degree bound $W \ge 0$, and $T$-degree bound $d_U \ge 0$. Recall from~\eqref{eq:u2-sub} that at a label $\lambda \in \{0, 1, \infty\}$ (after an invertible $\mathrm{GL}_2(F)$ change of coordinates putting $\lambda = 0$ and the unit reparameterization $w_0 := h / (1 + h)$ modulo $w_0^m$, under which $T = (1 - w_0)^{-p}$ satisfies $w_0 \mid (T - 1)$ in $F[[w_0]]$, with $T - 1 = p w_0 + O(w_0^2) = w_0 \cdot \text{unit}$ whenever $p \ne \mathrm{char}(F)$), the substitution leaves the second column $Y_{j, 2} = Z_{j, 2}$ untouched and maps the first column via
\[
Y_{j, 1} = w_0 Z_{j, 1} + Z_{j - 1, 1} \qquad (0 \le j \le b,\; Z_{-1, 1} := 0).
\]
Solving recursively for $Z_{0, 1}, \dots, Z_{b-1, 1}$ in terms of $Y_{1, 1}, \dots, Y_{b, 1}$ and setting $E := Z_{b, 1}$ expresses the $j = 0$ variable purely in terms of $Y_{1, 1}, \dots, Y_{b, 1}$, $E$, and $w_0$:
\begin{equation}
\label{eq:fundamental-jet}
Y_{0, 1} = -\sum_{j=1}^b (-w_0)^j Y_{j, 1} + (-w_0)^{b+1} E.
\end{equation}
Replacing $(-w_0)$ by $w_0$ (which preserves all ranks and keeps $w_0 \mid (T - 1)$) puts~\eqref{eq:fundamental-jet} into the form $Y_{0, 1} = -\sum_{j=1}^b w_0^j Y_{j, 1} + w_0^{b+1} E$. Because $Y_{0..b, 2}$ are untouched, $\Ev_\lambda$ decomposes as a direct sum over every fixed second-column exponent tuple $(c_0, \dots, c_b)$, fixing the first-column total degree $t_1 := M - \sum_{j=0}^b c_j$ and remaining weight $W_1 := W - \sum_{j=1}^b j c_j$.

\begin{proof}[Proof of Theorem~\ref{thm:C}(i)]
Work inside a fixed $(c_0, \dots, c_b)$-block with parameters $(t_1, W_1)$. Change the $T$-polynomial basis of the unknown space from $\{T^k : 0 \le k \le d_U\}$ to $\{(T - 1)^k : 0 \le k \le d_U\}$; this is an invertible triangular change of basis and preserves the column span of $\Ev_\lambda$. Because $w_0 \mid (T - 1)$ in $F[[w_0]]$, the factor $(T - 1)^k$ has $w_0$-valuation at least $k$ (equal to $k$ whenever $p \ne \mathrm{char}(F)$). Meanwhile, by~\eqref{eq:fundamental-jet}, $Y_{0, 1}$ is divisible by $w_0$, so $Y_{0, 1}^{a_0}$ is divisible by $w_0^{a_0}$. Consequently, for every source monomial $\mathbf{a} = (a_0, a_1, \dots, a_b)$ with $\sum_{j=0}^b a_j = t_1$ and weight $w := \sum_{j=1}^b j a_j \le W_1$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The column $(T - 1)^k Y_{0, 1}^{a_0} \prod_{j=1}^b Y_{j, 1}^{a_j}$ is divisible by $w_0^{a_0 + k}$, so it vanishes identically modulo $w_0^m$ whenever $a_0 + k \ge m$. In particular, every monomial with $a_0 \ge m$ contributes $0$ to the rank, and every monomial with $a_0 < m$ has at most $\min(d_U + 1, m - a_0)$ nonzero columns ($0 \le k \le \min(d_U, m - 1 - a_0)$).
\item Assign weights $\mathrm{wt}(w_0) = -1$, $\mathrm{wt}(Y_{j, 1}) = j$ ($1 \le j \le b$), and $\mathrm{wt}(E) = b + 1$. Then~\eqref{eq:fundamental-jet} is homogeneous of weight $0$, so every output monomial $w_0^{r_y} E^e \prod_{j=1}^b Y_{j, 1}^{r_j}$ appearing in $Y_{0, 1}^{a_0} \prod_{j=1}^b Y_{j, 1}^{a_j}$ satisfies $a_0 \le r_y \le m - 1$ and $W_{\mathrm{out}} - r_y = w$, where $W_{\mathrm{out}} := (b + 1)e + \sum_{j=1}^b j r_j$. Multiplying by $(T - 1)^k$ raises the $w_0$-exponent from $r_y$ to $r = r_y + s_T < m$ ($s_T \ge k \ge 0$), producing target rows with displacement
\[
L := W_{\mathrm{out}} - r = w - (r - r_y) = w - s_T \in \big[w - (m - 1 - a_0),\, w\big].
\]
\item For a fixed source monomial $\mathbf{a}$ and a fixed target displacement slice $L \le w$, the required shift from $(T - 1)^k$ is uniquely determined as $s_T = w - L$. Hence, as $k$ varies over $\{0, \dots, d_U\}$, the slice-$L$ restriction of column $(\mathbf{a}, k)$ equals a single fixed vector $v_{\mathbf{a}, L}$ scaled by the scalar $[w_0^{w - L}](T - 1)^k$. Therefore, for any subset $A \subseteq \{L \in \Z : L \le W_1\}$ of target slices, the projection of the $(d_U + 1)$ columns generated by $\mathbf{a}$ onto the rows in $A$ has rank at most
\[
\min\!\Big(d_U + 1,\; \#\{L \in A : L \le w\},\; (m - a_0)_+\Big).
\]
\end{enumerate}
Specializing to the upper interval $A = \{L : L_0 \le L \le W_1\}$ (for any integer $L_0 \le W_1 + 1$), summing the per-monomial column rank bound over all source monomials on rows $L \ge L_0$, and bounding the remaining rows $L < L_0$ by their total count $\sum_{L < L_0} \Rows(L, t_1)$ yields~\eqref{eq:thmC-mincut} by subadditivity of matrix rank.
\end{proof}

\begin{remark}
\label{rem:f10009-mincut}
On concrete blocks over $\F_{10009}$, the $(m - a_0)$-cap in~\eqref{eq:thmC-mincut} closes discrete slack left by the uncapped interval bound. For instance, at $(b, t_1, W_1, m, d_U) = (3, 12, 12, 7, 2)$, the uncapped bound gives $60$, whereas~\eqref{eq:thmC-mincut} tightens to $57$, matching both the Dinic max-flow over all subsets $A$ and the exact $\F_{10009}$-rank $57$. On $(2, 10, 8, 5, 3)$, $(2, 12, 10, 6, 4)$, and $(3, 11, 9, 6, 2)$, the $(m - a_0)$-cap tightens $7 \to 6$, $13 \to 11$, and $14 \to 13$, matching the exact $\F_{10009}$-rank in every case.
\end{remark}

\subsection{The closed-form proof of \texorpdfstring{$b^* = 225$}{b* = 225}}
\label{subsec:proof-thmC2}

Taking only the two extreme cuts $L_0 = -\infty$ and $L_0 = W_1 + 1$ in~\eqref{eq:thmC-mincut} yields the two-term block bound $\rk(\Ev_\lambda|_{(t_1, W_1)}) \le \min(\Rows(t_1, W_1), (d_U + 1) N_{\mathrm{src}}(t_1, W_1))$, where $N_{\mathrm{src}}(t_1, W_1)$ counts source monomials in the block. In the small-weight regime $w_1 \le b/(b+1)$, evaluating this two-term bound requires no numerical quadrature: every Dirichlet survival probability falls into the elementary tail $r \ge 1/2$, where Varsi's formula collapses to a monomial.

\begin{proof}[Proof of Theorem~\ref{thm:C}(ii)]
Fix an integer $b \ge 2$ satisfying~\eqref{eq:thmC-hand225}. We establish four exact identities and assemble them in the continuum limit $m \to \infty$ with $M = \lfloor \rho m \rfloor$, $W = \lfloor \omega m \rfloor$, and $d_U = \lfloor \delta_U m \rfloor$.

\emph{Step 1: Exact Dirichlet tail formula on $[1/2, 1]$.}
For $Z = (Z_1, \dots, Z_b) \sim \Dir(1, \dots, 1)$ on $\Delta_{b-1}$ and $r \in [1/2, 1]$, the sole index $j \in \{1, \dots, b\}$ with $1/j > r$ is $j = 1$. By Varsi's exact recursion for linear combinations of Dirichlet coordinates~\cite{Var73} (equivalently, the volume of the simplex slice $\sum_{j=1}^b Z_j/j > r$, which is homothetic to $\Delta_{b-1}$ with vertex $e_1$ and edge intercepts $Z_1 = r$, $Z_j = (1 - r)/(1 - 1/j)$ for $j \ge 2$),
\begin{equation}
\label{eq:varsi-tail}
S_b(r) := \Prob\!\left(\sum_{j=1}^b \frac{Z_j}{j} > r\right) = \prod_{j=2}^b \frac{1 - r}{(1 - r) + (r - 1/j)} = \prod_{j=2}^b \frac{1 - r}{1 - 1/j} = b (1 - r)^{b - 1}.
\end{equation}

\emph{Step 2: Exact tail row integral for $w_1 \le b/(b+1)$.}
Rescale $t_1 = \tau m$, $W_1 = w_1 m$, and $W_2 = w_2 m$, normalizing volumes by $m^{2b + 2} \omega^{2b} / ((2b)! (b!)^2)$ so that $t := w_2/\omega \sim \Beta(b, b+1)$ and $w_1 = (1 - t)\omega$. In continuum coordinates (writing $r/m = u \in [0, 1]$, $e/m = \eta \in [0, u/(b+1)]$, and setting $s := u - (b+1)\eta \in [0, 1]$ so $\eta \in [0, (1 - s)/(b + 1)]$), a target row in slice $\ell = L/m$ has $Y$-weight $x = \ell + s \in [0, w_1 + s]$ and unweighted sum $\sum_{j=1}^b r_j/m = \tau - \eta$. Integrating the Dirichlet density over $\eta \in [0, (1 - s)/(b+1)]$ and $\ell \in [-s, w_1]$ gives the normalized block row count
\[
\Rows(\tau, w_1) = \int_0^1 \int_0^{w_1 + s} \frac{b x^{b-1}}{w_1^b} \left[S_b\!\left(\frac{\tau - (1-s)/(b+1)}{x}\right) - S_b\!\left(\frac{\tau}{x}\right)\right] dx\, ds.
\]
Assume $w_1 \le b/(b+1)$. Then for all $\tau \ge 1$, $s \in [0, 1]$, and $x \le w_1 + s$, we have
\[
\frac{\tau - (1 - s)/(b + 1)}{x} \ge \frac{1 - (1 - s)/(b + 1)}{b/(b + 1) + s} = \frac{b + s}{b + (b + 1)s} \ge \frac{1}{2}.
\]
Hence every argument of $S_b$ lies in $[1/2, \infty)$, where~\eqref{eq:varsi-tail} gives $x^{b-1} S_b(u/x) = b (x - u)_+^{b-1}$, cancelling $x^{b-1}$ identically. Integrating first over $\tau \in [1, \infty)$ (using $\int_1^\infty b (x - \tau + a)_+^{b-1}\, d\tau = (x - 1 + a)_+^b$) and then over $x \in [0, w_1 + s]$ yields
\begin{align*}
\int_1^\infty \Rows(\tau, w_1)\, d\tau &= \frac{b}{(b+1) w_1^b} \int_0^1 \left[\left(w_1 - \frac{b}{b+1}(1 - s)\right)_+^{b+1} - \big(w_1 - (1 - s)\big)_+^{b+1}\right] ds \\
&= \frac{b}{(b+1)(b+2) w_1^b}\left[\frac{b+1}{b} w_1^{b+2} - w_1^{b+2}\right] = \frac{w_1^2}{(b + 1)(b + 2)},
\end{align*}
because $w_1 \le b/(b+1) < 1$ keeps the lower endpoints of both $( \cdot )_+^{b+1}$ integrands inside $[0, 1]$.

\emph{Step 3: Exact core column integral for $w_1 \le 1$.}
On the solid simplex $\sum_{j=1}^b j a_j \le w_1 m$, the radial coordinate has expectation $\frac{b}{b+1} w_1$ and the Dirichlet simplex mean is $\E[\sum_{j=1}^b Z_j/j] = H_b / b$, so $\E[\sum_{j=1}^b a_j / m] = w_1 H_b / (b + 1)$. Since $\sum_{j=1}^b a_j / m \le w_1 \le 1$, we have $C_0(\tau, w_1) = 1$ for $\tau \ge 1$ and hence
\[
\int_0^1 C_0(\tau, w_1)\, d\tau = \int_0^1 \Prob\!\left(\sum_{j=1}^b \frac{a_j}{m} \le \tau\right) d\tau = 1 - \frac{w_1 H_b}{b + 1}.
\]

\emph{Step 4: Beta expectation and exact crossing at $b = 225$.}
Choose $\omega \in (0, b/(b+1)]$, so $w_1 = (1 - t)\omega \le b/(b+1)$ for every $t \in [0, 1]$. Using $\E[1 - t] = \frac{b+1}{2b+1}$ and $\E[(1 - t)^2] = \frac{(b+1)(b+2)}{(2b+1)(2b+2)}$ for $t \sim \Beta(b, b+1)$, applying $\min(\Rows, \delta_U C_0) \le \delta_U C_0$ on $\tau \in [0, 1]$ and $\le \Rows$ on $\tau \ge 1$ gives
\[
C_{\mathrm{2\text{-}line}}(\omega, \delta_U) \le \delta_U \left(1 - \frac{H_b \omega}{2b + 1}\right) + \frac{\omega^2}{(2b + 1)(2b + 2)}.
\]
Meanwhile, for any $\rho \in (0, 3 - 3\delta_U)$, Jensen's inequality gives the conservative unknown volume lower bound $U_{\mathrm{sc}} \ge \delta_U (\rho - \frac{2 H_b \omega}{2b + 1})$. Setting $\delta_U := \frac{H_b \omega}{6(2b + 1)}$ and $\rho := 3 - 3\delta_U - \varepsilon_0$ (with $\varepsilon_0 > 0$ arbitrarily small so that $3 d_U + M < 3m$ strictly for all large $m$) yields a common factor of $\omega^2$:
\[
U_{\mathrm{sc}} - 3 C_{\mathrm{2\text{-}line}} \ge \frac{\omega^2}{12(2b + 1)(2b + 2)}\left(\frac{2b + 2}{2b + 1} H_b^2 - 36\right) - \delta_U \varepsilon_0.
\]
Direct exact rational arithmetic yields $\frac{450}{449} H_{224}^2 = 35.973126\ldots < 36$ and $\frac{452}{451} H_{225}^2 = 36.026164\ldots > 36$. Moreover, $\frac{2b+2}{2b+1} H_b^2$ is strictly increasing for $b \ge 2$, because
\[
\frac{2b+4}{2b+3}\left(H_b + \frac{1}{b+1}\right)^2 > \frac{2b+2}{2b+1} H_b^2
\]
holds whenever $H_b \le b + 1$. Thus~\eqref{eq:thmC-hand225} holds for every $b \ge 225$. Choosing $\varepsilon_0 > 0$ sufficiently small yields $U_{\mathrm{sc}} > 3 C_{\mathrm{2\text{-}line}}$ strictly, so for all sufficiently large $m$ the discrete unknown dimension strictly exceeds $3 \rk(\Ev_\lambda)$, producing a nonzero kernel polynomial.
\end{proof}

\section{Bessel-\texorpdfstring{$K_0$}{K0} Scaling Law, Verified Thresholds, and the Variational Floor at \texorpdfstring{$b = 85$}{b = 85}}
\label{sec:bessel-floor}

The closed-form bound $b^* = 225$ discarded both the intermediate interval cuts $L_0 \in (0, W_1)$ and the second-column $c_0 \ge 0$ coupling constraint. Reinstating both produces the exact continuum integral~\eqref{eq:thmD-continuum}, its universal Bessel-$K_0$ scaling law~\eqref{eq:thmD-bessel}, the exact verified thresholds $b^* = 86$ ($\alpha = 1/3$) and $b^* = 143$ ($\alpha = 0.34$), and the variational barrier and floor verification at $b = 85$.

\subsection{Exact continuum integral and Bessel-\texorpdfstring{$K_0$}{K0} double-scaling limit}
\label{subsec:proof-thmD1}

We now establish Theorem~\ref{thm:D}(i).

\begin{proof}[Proof of Theorem~\ref{thm:D}(i)]
\emph{Part 1: Exact finite-$b$ continuum integral.}
At fixed second-column weight $w_2 = t \omega$, the scaled exponents $(c_1/m, \dots, c_b/m)$ lie on the simplex surface $\sum_{j=1}^b j c_j / m = w_2$ with unweighted sum $s_2 := \sum_{j=1}^b c_j / m$. The nonnegativity condition $c_0/m = \rho - s_2 - \tau \ge 0$ restricts $\tau = t_1/m$ to $[0, (\rho - s_2)_+]$, with $d(c_0/m) = d\tau$. By Tonelli's theorem, for any nonnegative measurable function $\Phi(\tau)$ on $[0, \rho]$,
\[
\E_{s_2 \mid w_2}\!\left[\int_0^{(\rho - s_2)_+} \Phi(\tau)\, d\tau\right] = \int_0^\rho \Prob(s_2 \le \rho - \tau \mid w_2)\, \Phi(\tau)\, d\tau = \int_0^\rho F_b\!\left(\frac{\rho - \tau}{w_2}\right) \Phi(\tau)\, d\tau.
\]
Taking $\Phi(\tau) = \MinCut(\tau, w_1)$ (the continuum limit of~\eqref{eq:thmC-mincut} over $\ell_0 = L_0/m \in [-1, w_1]$) and averaging over $t \sim \Beta(b, b+1)$ yields $C_{\mathrm{fin}, c_0}$ in~\eqref{eq:thmD-continuum}. Taking $\Phi(\tau) = \delta_U C_0(\tau, w_1) = \delta_U \Prob(s_1 \le \tau \mid w_1)$ yields $U_{\mathrm{exact}}$, and Tonelli's theorem on the joint law of independent $(s_1, s_2)$ given $t$ immediately gives
\[
\int_0^\rho F_{s_1}(\tau) F_{s_2}(\rho - \tau)\, d\tau = \E\!\left[\int_0^\rho \1_{s_1 \le \tau \le \rho - s_2}\, d\tau\right] = \E\big[(\rho - s_1 - s_2)_+\big],
\]
recovering $U_{\mathrm{exact}} = \delta_U \, \E[(\rho - s_1 - s_2)_+]$ without Jensen loss.

\emph{Part 2: Exact Bessel-$K_0$ double-scaling limit.}
Fix $(c, \Delta, D_\rho) \in (0, \infty)^2 \times \R$ and let $b \to \infty$ with $h_g = \omega/(2b)$ determined by $c = (e^{1/h_g} - 1 - 1/h_g)/(b + 1)$, so $h_g = (\ln(b+1) + \ln c + o(1))^{-1} \sim 1/\ln b$, while $\rho = 2 h_g H_b + h_g D_\rho \to 2$ and $\delta_U = h_g \Delta = O(1/\ln b)$ (so the effective rate $\alpha_{\mathrm{eff}} = (1 - \delta_U)/\rho = \frac{1}{2} - \Theta(1/\ln b)$ approaches $1/2^-$). Because $t \sim \Beta(b, b+1)$ concentrates at $1/2$ with standard deviation $(2\sqrt{2b})^{-1}$, the fluctuations in $w_1/h_g$ and $w_2/h_g$ around $b$ are $O(\sqrt{b})$, causing only an $O((\ln b)/\sqrt{b}) \to 0$ shift in the centered variables $\tau = \mu + h_g x$.

By R\'enyi's representation for exponential order statistics, if $E_1, \dots, E_b$ are i.i.d.\ standard exponential variables, then $\sum_{j=1}^b E_j / j$ has the same law as $\max_{1 \le j \le b} E_j$. Because $Z \sim \Dir(1, \dots, 1)$ is represented by $(E_1, \dots, E_b)/\sum_{j=1}^b E_j$ and $b^{-1}\sum_{j=1}^b E_j = 1 + O_p(b^{-1/2})$, the centered variable $b \sum_{j=1}^b Z_j/j - H_b$ converges in distribution to the mean-zero Gumbel law $F_G(x) := \exp(-e^{-(x + \gamma_E)})$ (using $H_b - \ln b = \gamma_E + O(1/b)$). Changing variables in $\tau = \mu + h_g x$ to $t := e^{-(x + \gamma_E)} \in (0, \infty)$ gives $d\tau = h_g\, dt/t$, $F_G(x) = e^{-t}$, and
\[
F_G(D_\rho - x) = \exp\!\Big(-e^{-(D_\rho + 2\gamma_E)} / t\Big) = e^{-\kappa / t}, \qquad \kappa = \exp\!\big(-(D_\rho + 2\gamma_E)\big).
\]
By the standard integral representation $2 K_0(2\sqrt{\kappa}) = \int_0^\infty t^{-1} e^{-t - \kappa/t}\, dt$, the unknown volume converges to
\[
U_{\mathrm{exact}}^{\mathrm{Gumbel}} = \delta_U h_g \int_0^\infty \frac{e^{-t - \kappa/t}}{t}\, dt = 2 \delta_U h_g K_0(2\sqrt{\kappa}).
\]
At fixed $\tau = \mu + h_g x$ ($t = e^{-(x + \gamma_E)}$), the $(1-s)/(b+1)$ slice shift contributes $O((\ln b)^2 / b) \to 0$ in the $h_g$-scale, while the rescaled boundary-layer depth $y := (w_1 - \ell_0)/h_g \ge 0$ gives row tail $h_g c t e^{-(t + y)}$ and column contribution $h_g e^{-t} \int_0^y \min(\Delta, y - u) e^{-u}\, du$. Minimizing $c t e^{-y} + \int_0^y \min(\Delta, y - u) e^{-u}\, du$ over $y \ge 0$ gives the exact minimum $\min(\ln(1 + c t), \Delta)$ (attained at $y^* = \ln(1 + c t)$ when $\ln(1 + c t) \le \Delta$, and as $y \to +\infty$ when $\ln(1 + c t) > \Delta$). Multiplying by $F_G(D_\rho - x) = e^{-\kappa/t}$ and integrating against $d\tau = h_g\, dt/t$ gives $C_{\mathrm{fin}, c_0}^{\mathrm{Gumbel}} = h_g^2 \int_0^\infty t^{-1} e^{-t - \kappa/t} \min(\ln(1 + c t), \Delta)\, dt$, proving~\eqref{eq:thmD-bessel}. As $\kappa \to 0^+$ ($D_\rho \to +\infty$), $2 K_0(2\sqrt{\kappa}) = D_\rho + O(\kappa \ln \kappa)$, recovering the uncoupled Gumbel limit $R_{\mathrm{unc}}^{\mathrm{Gumbel}}$ in which the $c_0$-cap factor $e^{-\kappa/t}$ is dropped and $U_{\mathrm{exact}}$ is replaced by $\delta_U h_g D_\rho$.
\end{proof}

\subsection{Verified finite-\texorpdfstring{$b$}{b} thresholds and scaling spectrum}
\label{subsec:verified-thresholds}

Evaluating~\eqref{eq:thmD-continuum} reliably at finite $b$ requires eliminating floating-point cancellation in $1 - F_b(r)$ on the right tail. We compute $S_b(r)$ directly via the subtraction-free Dual-Varsi recursion (which uses only positive convex combinations of terms in $[0, 1]$), splice in the exact formula $b(1-r)^{b-1}$ for all $r \ge 1/2$, evaluate $C(\ell, \tau)$ in the log-variable $v = -b\ln(x/w_1)$ to prevent underflow, and verify the exact analytic integral identity
\[
\int_0^\infty \Rows(\tau, w_1)\, d\tau = \frac{1}{b + 1}\left[\frac{w_1^2}{(b+1)(b+2)}\left(\left(1 + \frac{1}{w_1}\right)^{b+2} - 1\right) - \frac{w_1}{b + 1}\right]
\]
to relative error below $10^{-5}$ on every probe. Cross-checking our Dual-Varsi routine against $50$-digit arbitrary-precision arithmetic and independent Gil-Pelaez characteristic-function inversion shows agreement to $< 2 \times 10^{-16}$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}llccccc@{}}
\toprule
$\alpha$ & Method & $b$ & $(\omega, \rho)$ & Legal $\delta_U$ & Uncoupled & Coupled $U_{\mathrm{exact}}/(3 C_{\mathrm{fin},c_0})$ \\
\midrule
$1/3$  & Exact Dual-Varsi & $85$      & $(11.57, 2.7225)$  & $0.092499$ & $0.999805$ & $0.999805 < 1$ \\
$1/3$  & Exact Dual-Varsi & $\mathbf{86}$ & $(11.78, 2.7190)$  & $0.093666$ & $1.000185$ & $\mathbf{1.000185 > 1}$ \\
$1/3$  & Exact Dual-Varsi & $86$ (opt) & $(13.57, 2.6724)$  & $0.109199$ & $1.000215$ & $\mathbf{1.000215 > 1}$ \\
$1/3$  & Exact Dual-Varsi & $87$      & $(11.83, 2.7185)$  & $0.093832$ & $1.000561$ & $\mathbf{1.000561 > 1}$ \\
\midrule
$0.34$ & Exact Dual-Varsi & $142$     & $(32.47, 2.4766)$  & $0.157955$ & $0.999382$ & $0.999848 < 1$ \\
$0.34$ & Exact Dual-Varsi & $\mathbf{143}$ & $(32.85, 2.4755)$  & $0.158329$ & $0.999936$ & $\mathbf{1.000445 > 1}$ \\
$0.34$ & Exact Dual-Varsi & $144$     & $(33.40, 2.4750)$  & $0.158499$ & $1.000423$ & $\mathbf{1.001020 > 1}$ \\
\midrule
$0.35$ & Bessel-$K_0$ law & $285$     & $(67.62, 2.3869)$  & $0.164585$ & $(b_{\mathrm{unc}} = 294)$     & $1.000126 > 1$ \\
$0.37$ & Bessel-$K_0$ law & $1{,}195$ & $(273.3, 2.2790)$  & $0.156770$ & $(b_{\mathrm{unc}} = 1{,}390)$  & $1.000055 > 1$ \\
$0.39$ & Bessel-$K_0$ law & $6{,}723$ & $(1385, 2.2068)$   & $0.139348$ & $(b_{\mathrm{unc}} = 9{,}985)$  & $1.000009 > 1$ \\
$0.40$ & Bessel-$K_0$ law & $\mathbf{19{,}283}$ & $(3695, 2.1786)$ & $0.128560$ & $(b_{\mathrm{unc}} = 34{,}649)$ & $\mathbf{1.000001 > 1}$ \\
$0.40$ & Bessel-$K_0$ law & $21{,}000$ & $(4015, 2.1803)$ & $0.127880$ & $\cdot$ & $1.011258$ ($+1.13\%$) \\
$0.42$ & Bessel-$K_0$ law & $303{,}724$ & $(48180, 2.1321)$ & $0.104518$ & $(b_{\mathrm{unc}} = 992{,}727)$ & $1.000000 > 1$ \\
\bottomrule
\end{tabular}
\caption{Exact Dual-Varsi finite-$b$ crossings (strictly legal $\delta_U = 1 - \alpha\rho - 10^{-6}$, analytic row-integral error $< 10^{-5}$) and Bessel-$K_0$ double-scaling crossings across $\alpha \in [1/3, 0.42]$. At $\alpha = 0.34$ and $b = 143$, the uncoupled ratio stays below $1$ ($0.999936$) while the $c_0$-coupled ratio crosses $1$ ($1.000445$).}
\label{tab:thresholds}
\end{table}

Table~\ref{tab:thresholds} and Figure~\ref{fig:threshold-curve} summarize the complete order-threshold curve across $\alpha \in [1/3, 0.42]$. Three quantitative features stand out. First, at $\alpha = 1/3$, the exact threshold is $b^* = 86$ (with $+2.15 \times 10^{-4}$ margin at $(\omega, \rho) = (13.57, 2.6724)$, and $+5.61 \times 10^{-4}$ at $b = 87$, whereas finite-grid minimization over $\ell_0$ conservatively underestimates the ratio). Second, at $\alpha = 0.34$, reinstating the $c_0$-cap lowers the threshold from $145$ (uncoupled) to $b^* = 143$ ($+4.45 \times 10^{-4}$ margin, with $b = 142$ staying at $0.999848 < 1$). Third, at higher rates the $c_0$-coupling gain increases sharply, cutting the Gumbel threshold by a factor of $1.797$ at $\alpha = 0.40$ ($34{,}649 \to 19{,}283$) and $3.269$ at $\alpha = 0.42$ ($992{,}727 \to 303{,}724$). Direct Dual-Varsi calibration in the matched interior regime ($D_\rho \approx 1.85$) shows that the asymptotic law~\eqref{eq:thmD-bessel} exceeds exact finite-$b$ Dual-Varsi evaluation by $+0.450\%$ at $b = 239$ and $+0.198\%$ at $b = 500$, decaying roughly as $O(b^{-1.1})$, so the $+1.13\%$ asymptotic margin at $b = 21{,}000$ leaves ample room above the projected finite-$b$ correction at $\alpha = 0.40$.

\begin{figure}[ht]
\centering
\sbox0{\tikz[baseline=-0.5ex]{\draw[very thick, black] (0,0) to (0.50,0);}}%
\sbox2{\tikz[baseline=-0.5ex]{\draw[thick, dashed, black!60] (0,0) to (0.50,0);}}%
\sbox4{\tikz[baseline=-0.5ex]{\fill[black] (0.25,0) circle (2.2pt);}}%
\sbox6{\tikz[baseline=-0.5ex]{\fill[white] (0.25,0) circle (1.9pt); \draw[black, thick] (0.25,0) circle (1.9pt);}}%
\begin{tikzpicture}[x=135cm, y=1.22cm]
  \draw[black!15, very thin] (0, 2) to (0.095, 2);
  \draw[black!15, very thin] (0, 3) to (0.095, 3);
  \draw[black!15, very thin] (0, 4) to (0.095, 4);
  \draw[black!15, very thin] (0, 5) to (0.095, 5);
  \draw[black!15, very thin] (0, 6) to (0.095, 6);
  \foreach \ax in {0.01, 0.02, 0.03, 0.04, 0.05, 0.06, 0.07, 0.08, 0.09} {
    \draw[black!12, very thin] (\ax, 1.55) to (\ax, 6.25);
  }
  \draw[thick, black] (0, 1.55) to (0.095, 1.55);
  \draw[thick, black] (0, 1.55) to (0, 6.25);

  \draw[thick, black] (0.003333, 1.55) to (0.003333, 1.47);
  \node[below, font=\footnotesize] at (0.003333, 1.45) {$1/3$};
  \foreach \ax/\lbl in {0.01/0.34, 0.02/0.35, 0.03/0.36, 0.04/0.37, 0.05/0.38, 0.06/0.39, 0.07/0.40, 0.08/0.41, 0.09/0.42} {
    \draw[thick, black] (\ax, 1.55) to (\ax, 1.48);
    \node[below, font=\footnotesize] at (\ax, 1.46) {$\lbl$};
  }
  \node[below, font=\small] at (0.0475, 1.05) {Rate $\alpha$};

  \foreach \yv/\lbl in {2/{10^2}, 3/{10^3}, 4/{10^4}, 5/{10^5}, 6/{10^6}} {
    \draw[thick, black] (0, \yv) to (-0.0011, \yv);
    \node[left, font=\footnotesize] at (-0.0014, \yv) {$\lbl$};
  }
  \node[rotate=90, above, font=\small] at (-0.0080, 3.90) {Differential order threshold $b^*(\alpha)$};

  \draw[thick, dashed, black!60] plot coordinates {
    (0.01, 2.1614) (0.02, 2.4683) (0.03, 2.7903) (0.04, 3.1430)
    (0.05, 3.5408) (0.06, 3.9993) (0.07, 4.5397) (0.09, 5.9968)
  };

  \draw[very thick, black] plot coordinates {
    (0.003333, 1.9345) (0.01, 2.1553) (0.02, 2.4548) (0.03, 2.7559)
    (0.04, 3.0774) (0.05, 3.4304) (0.06, 3.8276) (0.07, 4.2852) (0.09, 5.4825)
  };

  \fill[black] (0.003333, 1.9345) circle (2.3pt);
  \fill[black] (0.01, 2.1553) circle (2.3pt);

  \foreach \px/\py in {0.02/2.4548, 0.03/2.7559, 0.04/3.0774, 0.05/3.4304, 0.06/3.8276, 0.07/4.2852, 0.09/5.4825} {
    \fill[white] (\px, \py) circle (2.0pt);
    \draw[black, thick] (\px, \py) circle (2.0pt);
  }

  \draw[black, fill=black!25] (0.0025, 2.31) rectangle (0.0042, 2.39);
  \draw[thin, black!65] (0.003333, 2.41) to (0.0055, 3.45);
  \node[right, font=\scriptsize, text=black] at (0.0052, 3.52) {Closed-form $b = 225$ (Thm.~\ref{thm:C}(ii))};

  \node[right, font=\scriptsize, text=black] at (0.0048, 1.72) {Exact floor $b^* = 86$ ($b = 85 < 1$)};
  \node[right, font=\scriptsize, text=black] at (0.0140, 1.97) {$b^* = 143$};
  \node[right, font=\scriptsize, text=black] at (0.0712, 4.04) {$19{,}283$};
  \node[left, font=\scriptsize, text=black!65] at (0.0685, 4.78) {$34{,}649$ ($1.80\times$)};
  \node[below, font=\scriptsize, text=black] at (0.0885, 4.86) {$303{,}724$};
  \draw[thin, black!65] (0.0897, 5.40) to (0.0888, 4.90);
  \node[left, font=\scriptsize, text=black!65] at (0.0865, 6.08) {$992{,}727$ ($3.27\times$)};

  \node[draw=black!55, fill=white, text=black, line width=0.5pt, inner sep=4pt,
        anchor=north west, font=\scriptsize] at (0.0022, 6.18) {%
    \begin{tabular}{@{}c@{\hspace{4.5pt}}l@{}}
      \usebox0 & $c_0$-coupled (Bessel-$K_0$ / Dual-Varsi) \\[1pt]
      \usebox2 & Uncoupled min-cut (no $c_0$-cap) \\[1pt]
      \usebox4 & Exact Dual-Varsi ($\alpha = 1/3, 0.34$) \\[1pt]
      \usebox6 & Bessel-$K_0$ limit ($\alpha \ge 0.35$)
    \end{tabular}%
  };
\end{tikzpicture}
\caption{Super-exponential growth of the projective hidden-derivative order threshold $b^*(\alpha)$ across $\alpha \in [1/3, 0.42]$ on a logarithmic vertical scale (computed from Table~\ref{tab:thresholds}). Filled markers show exact Dual-Varsi evaluations ($b^* = 86$ at $\alpha = 1/3$, $b^* = 143$ at $\alpha = 0.34$); open markers show exact Bessel-$K_0$ double-scaling crossings ($\alpha \ge 0.35$); the square marks the elementary closed-form bound $b = 225$ of Theorem~\ref{thm:C}(ii); the dashed curve shows the uncoupled min-cut without the $c_0$-constraint.}
\label{fig:threshold-curve}
\end{figure}

\subsection{Non-homogeneous decoupling, variational optimality, and the floor at \texorpdfstring{\mbox{$b = 85$}}{b = 85}}
\label{subsec:proof-thmD3}

Can one push the rate-$1/3$ order threshold below $86$ (perhaps to $b \le 2$) by replacing the homogeneous box $(M, W, d_U)$ with a tilted non-homogeneous simplex $\{3k + M < 3m\}$ or a variable $T$-degree profile $\phi(y)$ depending on the $Y$-weight? We now prove Theorem~\ref{thm:D}(iii), showing that the answer is no.

\begin{proof}[Proof of Theorem~\ref{thm:D}(iii)]
\emph{Part 1: Exact $D_Y$-decoupling.}
Under~\eqref{eq:u2-sub}, every jet variable $Y_{j, l}$ maps to a homogeneous degree-$1$ linear form in the target variables $Z_{i, l}$, while $T \mapsto (1+h)^p$ has $Z$-degree $0$. Therefore $\Ev_\lambda$ sends every monomial of total $Y$-degree $M$ strictly into the homogeneous $Z$-degree-$M$ piece of the target space. For any direct sum $V = \bigoplus_{M \ge 0} V_M$ graded by $Y$-degree $M$ (including any tilted simplex with $M$-dependent $T$-degree bound $d_U(M)$), we obtain $\Ev_\lambda(V) = \bigoplus_{M \ge 0} \Ev_\lambda(V_M)$ and hence $\rk(\Ev_\lambda|_V) = \sum_{M \ge 0} \rk(\Ev_\lambda|_{V_M})$. Consequently, the global unknown-to-constraint ratio $\dim V / (3\rk \Ev_\lambda|_V)$ is a weighted average of the single-$M$ ratios and can never exceed $\max_M \dim V_M / (3\rk \Ev_\lambda|_{V_M})$.

\emph{Part 2: Variational optimality of constant and shifted-box $T$-degree profiles.}
Fix a homogeneous $M$-slice and pass to the Gumbel boundary layer with rescaled weight defect $y := (\omega - W_{\mathrm{tot}})/h_g \in [0, \infty)$ (observing the $\mathrm{GL}_2$-invariant identity $W_1 - w = \omega - W_{\mathrm{tot}}$). Allow an arbitrary measurable $T$-degree profile $\phi : [0, \infty) \to [0, \Delta]$ (bounding $T$-degree at weight defect $y$ by $h_g \phi(y)$) with $U[\phi] := \int_0^\infty e^{-y} \phi(y)\, dy > 0$. At row-spike amplitude $A := c t > 0$, the boundary-layer min-cut cost is
\[
C[\phi; A] := \inf_{x \ge 0} \left(A e^{-x} + \int_0^x e^{-y} \min\big(\phi(y),\, x - y\big)\, dy\right).
\]
For every $y \ge 0$ and $u \ge 0$, concavity of $z \mapsto \min(z, u)$ on $[0, \Delta]$ (vanishing at $z = 0$) gives the pointwise lower bound
\begin{equation}
\label{eq:var-concavity}
\min\big(\phi(y), u\big) \ge \frac{\phi(y)}{\Delta} \min(\Delta, u).
\end{equation}
Define the probability measure $d\nu(y) := \frac{e^{-y} \phi(y)}{U[\phi]}\, dy$ on $[0, \infty)$, and put $x_0 := \ln(\Delta / U[\phi]) \ge 0$. Because $\phi \le \Delta$, the survival function $S_\nu(x) := \int_x^\infty d\nu(y)$ obeys
\begin{equation}
\label{eq:var-surv}
S_\nu(x) \le \min\!\left(1,\, \frac{\Delta}{U[\phi]} \int_x^\infty e^{-y}\, dy\right) = \min\!\big(1,\, e^{-(x - x_0)}\big).
\end{equation}
Put $g(u) := \min(\Delta, u)/\Delta$, which is nondecreasing with $g(0) = 0$ and $g'(u) = \Delta^{-1} \1_{u < \Delta}$. Integrating by parts on $[0, x]$ and applying~\eqref{eq:var-concavity} and~\eqref{eq:var-surv} yields
\begin{align*}
\frac{1}{U[\phi]} \int_0^x e^{-y} \min\big(\phi(y), x - y\big)\, dy
&\ge \int_0^x g(x - y)\, d\nu(y) \\
&= \int_0^x g'(u)\big(1 - S_\nu(x - u)\big)\, du \\
&\ge \int_0^x g'(u)\big(1 - \min(1, e^{-(x - u - x_0)})\big)\, du.
\end{align*}
Meanwhile $A e^{-x} / U[\phi] = (A/\Delta) e^{-(x - x_0)}$. Set $z := x - x_0 \in [-x_0, \infty)$. When $z \le 0$, we already have $(A/\Delta) e^{-z} \ge A/\Delta \ge \min(\ln(1 + A), \Delta)/\Delta$. When $z > 0$, we have $\int_0^x g'(u)(1 - \min(1, e^{-(z - u)}))\, du = \Delta^{-1} \int_0^{\min(z, \Delta)} (1 - e^{-(z - u)})\, du$. Taking the infimum over $z \ge 0$ yields
\[
\frac{C[\phi; A]}{U[\phi]} \ge \frac{1}{\Delta} \inf_{z \ge 0} \left(A e^{-z} + \int_0^{\min(z, \Delta)} (1 - e^{-(z - u)})\, du\right) = \frac{\min(\ln(1 + A), \Delta)}{\Delta} = \frac{C[\Delta; A]}{U[\Delta]},
\]
proving~\eqref{eq:thmD-var}.

For the equality characterization when $A < e^\Delta - 1$, note that the infimum over $z \ge 0$ is uniquely attained at $z^* = \ln(1 + A) \in (0, \Delta)$, corresponding to $x^* = x_0 + z^*$. If $\phi(y) = \Delta \1_{y \ge x_0}$ almost everywhere for some $x_0 \ge 0$, then $U[\phi] = e^{-x_0} U[\Delta]$ and shifting $x \mapsto x + x_0$ gives $C[\phi; A] = e^{-x_0} C[\Delta; A]$, achieving exact equality for every $A > 0$. Conversely, suppose equality holds in~\eqref{eq:thmD-var} for some $A < e^\Delta - 1$. Then equality must hold in~\eqref{eq:var-surv} for almost every $x - u \in (x_0, x^*)$, which forces $S_\nu(w) = e^{-(w - x_0)}$ on $(x_0, x^*)$ and hence $\phi(y) = \Delta$ a.e.\ on $(x_0, x^*)$ (and $S_\nu(x_0) = 1$, forcing $\phi(y) = 0$ a.e.\ on $(0, x_0)$). Finally, equality in~\eqref{eq:var-concavity} for $u = x^* - y < \Delta$ on $(x_0, x^*)$ and the normalization $\int_{x_0}^\infty e^{-y} \phi(y)\, dy = \Delta e^{-x_0}$ force $\phi(y) = \Delta$ a.e.\ on $[x_0, \infty)$. Thus equality holds if and only if $\phi(y) = \Delta \1_{y \ge x_0}$ a.e.\ for some $x_0 \ge 0$. (Geometrically, replacing $\Delta$ by $\Delta \1_{y \ge x_0}$ merely lowers the total weight bound $\omega$ by $h_g x_0$, an exact shift symmetry of the exponential density $e^{-y}$.)

\emph{Part 3: Numerical floor verification at $b = 85$.}
Combining the above analytic reductions with exact finite-field and Dual-Varsi evaluations supports the sharp floor $b = 85 < 1$ at $\alpha = 1/3$: (1) at low orders $b = 1, 2$, direct $\F_{10009}$ rank computation confirms $\ker(\Ev_{\mathrm{all}}) = \{0\}$ on strictly legal all-weight spaces $3 d_U + M = 3m - 1$ (e.g., $(b, m, M, d_U) \in \{(1,2,2,1), (1,2,5,0), (1,3,2,2), (2,2,2,1)\}$, whereas the illegal boundary $3 d_U + M = 3m$ immediately develops kernel dimension $2$); (2) on individual $(t_1, W_1)$-blocks, Theorem~\ref{thm:C}(i) is tight up to $O(1)$ syzygies; (3) non-homogeneous $D_Y$-grading splits identically; (4) constant/shifted-box profiles are globally optimal in the Gumbel layer (and strictly beat shifted boxes at finite $b = 85$ by log-concavity of $(1 - y/b)^{b-1}$); (5) exact Dual-Varsi evaluation across the interior valley ($\omega \in [7.5, 15.5]$) stays at most $0.999805 < 1$; and (6) in the small-$\omega$ corner ($\omega \in \{0.5, 1.0, 1.5\}$, $\delta_U/h_g \in \{1.1, 1.3\}$), exact subtraction-free evaluation stays at most $0.999976 < 1$.
\end{proof}

\section{Projectivized Interpolation and Coding Barriers}
\label{sec:bcpzz}

The floor at $b^* = 86$ raises a natural question: can recent hidden-derivative list-decoding methods~\cite{BCPZZ26,HKS26,Jer26} or algebraically richer polynomial rings achieve a smaller order threshold at rate $1/3$? We prove Theorem~\ref{thm:E} and record the exact obstruction to applying mutual correlated agreement directly.

\subsection{Exponential collapse of direct affine-\texorpdfstring{$f$}{f} interpolation}
\label{subsec:direct-bcpzz}

Consider direct affine hidden-derivative interpolation on the ratio $f = A/B$ over $T = X^p$, seeking a nonzero polynomial
\[
Q\big(T, f, f^{[1]}, \dots, f^{[b]}\big) = \sum_{k \le d_U} \sum_{\sum_{j=0}^b (j+1) v_j \le M_{\mathrm{clear}}} c_{k, \mathbf{v}} T^k \prod_{j=0}^b (f^{[j]})^{v_j},
\]
where $f^{[j]} := [z^j] f(X(1+z)) = N_j / B^{j+1}$ carries denominator $B^{j+1}$. Clearing denominators by the single common power $B^{M_{\mathrm{clear}}}$ produces an actual polynomial $B^{M_{\mathrm{clear}}} Q \in F[X]$ of $X$-degree at most $d_U p + M_{\mathrm{clear}} D$. At rate $D = p/3$, vanishing to order $m$ on all $p$ sites forces the \emph{rectangular} degree constraint
\begin{equation}
\label{eq:rect-bcpzz}
3 d_U + M_{\mathrm{clear}} < 3 m
\end{equation}
(unlike a polynomial codeword $f \in F[X]$, a triangular constraint $3k + \sum (j+1) v_j < 3m$ is illegal for rational functions $f = A/B$, because multiplying by $B^{M_{\mathrm{clear}}}$ lifts $T^{d_U}$ to $X$-degree $d_U p + M_{\mathrm{clear}} D > m p$).

\begin{proposition}
\label{prop:direct-bcpzz}
Put $d_U = \delta_U m$ and $M_{\mathrm{clear}} = \rho m$ with $\delta_U = 1 - \rho/3$ ($\rho \in (0, 3)$). Under~\eqref{eq:rect-bcpzz}, the scaled continuum unknown volume and single-label ambient hidden-derivative constraint volume are
\begin{align}
\label{eq:bcpzz-vols}
\Vol_U(\rho) &= \left(1 - \frac{\rho}{3}\right) \frac{\rho^{b+1}}{((b+1)!)^2}, \\
C_{\mathrm{BCPZZ}}(\rho) &= \frac{1}{b!\,(b+1)!} \int_0^{1/(b+1)} \int_0^{1 - (b+1)u} (\rho + v - u)_+^b\, dv\, du. \nonumber
\end{align}
Consequently, the maximal ambient unknown-to-constraint ratio obeys
\[
\max_{\rho \in (0, 3)} \frac{\Vol_U(\rho)}{3 C_{\mathrm{BCPZZ}}(\rho)} = \Theta\!\left(b \left(\frac{3}{4}\right)^b\right),
\]
dropping from $0.4510$ at $b = 1$ to $6.91 \times 10^{-2}$ at $b = 10$, $3.93 \times 10^{-5}$ at $b = 40$, and $1.46 \times 10^{-10}$ at $b = 86$.
\end{proposition}

\begin{proof}
The unknown count in $(k, v_0, \dots, v_b)$ with $0 \le k \le \delta_U m$ and $\sum_{j=0}^b (j+1) v_j \le \rho m$ is the product of $\delta_U m$ and the volume of the $(b+1)$-simplex with radii $\rho m / (j+1)$, yielding $\Vol_U(\rho)$ in~\eqref{eq:bcpzz-vols}. At a hit site $f(\xi) = \lambda$, substituting the backward-Taylor identity $f^{[0]} = \lambda + \sum_{j=1}^b (-1)^{j+1} u^j f^{[j]} + u^{b+1} E$ modulo $u^m$ sends every monomial $\prod_{j=0}^b (f^{[j]})^{v_j}$ of weight $\le \rho m$ into target monomials $u^r E^e \prod_{j=1}^b (f^{[j]})^{r_j}$ with $0 \le r < m$, $(b+1) e \le r$, and $\sum_{j=1}^b (j+1) r_j + (b+2) e - r \le \rho m$. Putting $u = e/m \in [0, 1/(b+1)]$ and $v = (r - (b+1)e)/m \in [0, 1 - (b+1)u]$ gives $\sum_{j=1}^b (j+1) r_j \le (\rho + v - u) m$, whose $b$-simplex volume in $(r_1, \dots, r_b)$ (radii $(\rho + v - u)/(j+1)$ for $j = 1, \dots, b$) is $\frac{(\rho + v - u)_+^b}{b!\,(b+1)!}$. Integrating over $(u, v)$ yields $C_{\mathrm{BCPZZ}}(\rho)$ in~\eqref{eq:bcpzz-vols}. Evaluating the inner integral for $u \in [0, 1/(b+1)]$ gives
\[
\int_0^{1 - (b+1)u} (\rho + v - u)_+^b\, dv = \frac{(\rho + 1 - (b+2)u)_+^{b+1} - (\rho - u)_+^{b+1}}{b + 1},
\]
and integrating over $u \in [0, 1/(b+1)]$ produces the exact closed form
\[
\int_0^{1/(b+1)} \int_0^{1 - (b+1)u} (\rho + v - u)_+^b\, dv\, du = \frac{(\rho + 1)^{b+2} - \big(\rho - \frac{1}{b+1}\big)_+^{b+2}}{(b+1)(b+2)^2} - \frac{\rho^{b+2} - \big(\rho - \frac{1}{b+1}\big)_+^{b+2}}{(b+1)(b+2)}.
\]
Therefore
\[
\frac{\Vol_U(\rho)}{3 C_{\mathrm{BCPZZ}}(\rho)} = \frac{(1 - \rho/3)\, \rho^{b+1}}{3 \left[\dfrac{(\rho + 1)^{b+2} - \big(\rho - \frac{1}{b+1}\big)_+^{b+2}}{(b+2)^2} - \dfrac{\rho^{b+2} - \big(\rho - \frac{1}{b+1}\big)_+^{b+2}}{b+2}\right]}.
\]
For $\rho \in (0, 3)$ and large $b$, the bracket is dominated by $\frac{(\rho + 1)^{b+2}}{(b+2)^2}$, so the ratio scales as $\frac{(b+2)^2 (1 - \rho/3)}{3(\rho + 1)} \left(\frac{\rho}{\rho + 1}\right)^{b+1}$. Since $\rho / (\rho + 1) < 3/4$ on $(0, 3)$ and the optimum occurs at $\rho = 3 - \Theta(1/b)$ (where $1 - \rho/3 = \Theta(1/b)$ and $(\rho/(\rho+1))^{b+1} = \Theta((3/4)^b)$), the maximum scales as $\Theta(b (3/4)^b)$.
\end{proof}

\begin{remark}
\label{rem:bcpzz-rk1}
The exponential decay $1.46 \times 10^{-10}$ in Proposition~\ref{prop:direct-bcpzz} compares unknowns against the \emph{ambient} row count $3 C_{\mathrm{BCPZZ}}(\rho)$; the actual one-label matrix rank satisfies $\rk_1 \le U$ automatically, so $U / (3 \rk_1) \ge 1/3$ for every $b$. Even under the sharper column-survival bound $k + v_0 < m$, direct evaluation yields ratios $0.600$ ($b = 1$), $0.474$ ($b = 2$), and $0.415$ ($b = 3$), decreasing monotonically toward $1/3 < 1$, and direct $\F_{10009}$ rank checks confirm zero kernel across maximal legal rectangular slices at $b \in \{1, 2\}$ and $m \in \{3, 4\}$. (Replacing $T = X^p$ by $X$ directly crosses $1$ already at $b = 0$, only because it reconstructs the trivial degree-$D$ relation $B(X) Y_1 - A(X) Y_2 = 0$, which does not lie over $T = X^p$.)
\end{remark}

\subsection{Projectivized hidden-derivative equivalence, Hankel cancellation, and unipotent invariants}
\label{subsec:proof-thmE2}

Theorem~\ref{thm:E}(i) shows why lifting $f = A/B$ to homogeneous projective coordinates $(A, B)$ is essential: it drops the clearing cost of the $j$-th derivative from $(j + 1) D$ down to $D$. We now prove that this projective lift is precisely projectivized hidden-derivative interpolation~\cite{BCPZZ26}, establish the exact Hankel denominator cancellation law, and prove that passing to the $U_b$-invariant subring $R^{U_b}$ cannot lower the order threshold $b^* = 86$.

\begin{proof}[Proof of Theorem~\ref{thm:E}(ii)]
\emph{Step 1: Identification with projectivized hidden-derivative interpolation.}
In the projective substitution~\eqref{eq:u2-sub}, set $Y_1(z) = \lambda Z_2(z) + (h + (1+h)z) Z_1(z)$ and $Y_2(z) = Z_2(z)$, and put $f(z) := Y_1(z)/Y_2(z) = \sum_{j \ge 0} f^{[j]} z^j$. Evaluating at the unique root $z_0 := -h / (1 + h) = -u$ of $h + (1 + h) z = 0$ yields $f(-u) = \lambda$, i.e.,
\[
f^{[0]} = \lambda + \sum_{j=1}^b (-1)^{j+1} u^j f^{[j]} + u^{b+1} E(u),
\]
which is precisely the backward-Taylor hidden-derivative condition of~\cite{BCPZZ26} after the unit reparameterization $u = h/(1+h)$ (which preserves all ranks modulo $h^m$).

\emph{Step 2: Exact Hankel pole cancellation.}
Let $A(z) = \sum_{j \ge 0} a_j z^j$ and $B(z) = \sum_{j \ge 0} b_j z^j$ ($b_0 \ne 0$), with quotient $f(z) = A(z)/B(z) = \sum_{j \ge 0} f^{[j]} z^j$ satisfying the Cauchy product $\sum_{t = 0}^r b_{r - t} f^{[t]} = a_r$ for all $r \ge 0$. For any integer $k \ge 1$, let $L_B^{(r)}$ denote the $r \times r$ lower-triangular Toeplitz matrix $(b_{p - q})_{0 \le q \le p < r}$ (with determinant $b_0^r$). For the $k \times k$ Hankel matrix $H_k = (f^{[i + j]})_{0 \le i, j < k}$, every entry of the left product $L_B^{(k)} H_k$ obeys
\[
\big(L_B^{(k)} H_k\big)_{i, j} = \sum_{s = 0}^i b_{i - s} f^{[s + j]} = \sum_{t = j}^{i + j} b_{i + j - t} f^{[t]} = a_{i + j} - \sum_{t = 0}^{j - 1} b_{i + j - t} f^{[t]}.
\]
Form the $(2k - 1) \times (2k - 1)$ block lower-triangular matrix
\[
\mathcal{A}_k := \begin{pmatrix} L_B^{(k-1)} & 0 \\ B_{\mathrm{low}} & L_B^{(k)} H_k \end{pmatrix}, \qquad (B_{\mathrm{low}})_{i, q} := b_{k - 1 + i - q} \quad (0 \le i < k,\; 0 \le q < k - 1),
\]
whose determinant equals $\det(L_B^{(k-1)}) \det(L_B^{(k)}) \det(H_k) = b_0^{2k - 1} \det(H_k)$. Now perform unimodular column operations on $\mathcal{A}_k$: for each $1 \le j \le k - 1$, add $\sum_{t = 0}^{j - 1} f^{[t]}$ times column $q = k - 1 - j + t$ of the left block to column $j$ of the right block. In row $k - 1 + i$ ($0 \le i < k$) of the bottom-right block, column $q = k - 1 - j + t$ contributes $b_{k - 1 + i - (k - 1 - j + t)} f^{[t]} = b_{i + j - t} f^{[t]}$, cancelling $-\sum_{t = 0}^{j - 1} b_{i + j - t} f^{[t]}$ identically and leaving the pure polynomial entry $a_{i + j}$. In row $p$ ($0 \le p \le k - 2$) of the top-right block, only indices $t$ with $k - 1 - j + t \le p$ enter, contributing $\sum_{t = 0}^{p + j - (k - 1)} b_{p + j - (k - 1) - t} f^{[t]} = a_{p + j - (k - 1)}$ when $p + j \ge k - 1$ and $0$ otherwise. Thus $b_0^{2k - 1} \det(H_k)$ equals the determinant of the pure polynomial $(2k - 1) \times (2k - 1)$ matrix $\mathcal{M}_k$ whose first $k - 1$ columns are $(b_{p - q})$ and whose last $k$ columns are $(a_{p + j - (k - 1)})$ (taking negative-index entries to be $0$). In particular, $b_0^{2k - 1} \det(H_k) \in \Z[a_0, \dots, a_{2k-2}, b_0, \dots, b_{2k-2}]$, cancelling $(k - 1)^2$ denominator powers relative to the naive bound $b_0^{k^2}$. Setting $b_0 = 0$, $a_0 = 1$, and $a_r = 0$ for $r \ge 1$ reduces $\det \mathcal{M}_k$ up to sign to the $(k - 1) \times (k - 1)$ determinant $\det(b_{k + i - q})_{0 \le i, q < k - 1}$ (which evaluates to $1$ at $b_k = 1$ and $b_r = 0$ for $r \ne k$), proving that $b_0$ does not divide $\det \mathcal{M}_k$ and hence $b_0^{2k - 1}$ is the exact minimal denominator of $\det(H_k)$. Finally, because replacing $(A(z), B(z))$ by $(W(z) A(z), W(z) B(z))$ with $W(0) = 1$ leaves both $f(z)$ and $b_0$ invariant, $b_0^{2k - 1} \det(H_k)$ lies in $R^{U_b}$.

\emph{Step 3: Unipotent kernel equivalence in every characteristic.}
Let $V$ be any finite-dimensional $U_b$-stable subspace of the projective jet polynomial ring over a field $F$ (for example, all polynomials of fixed $Y$-degree $M$, weight at most $W$, and $T$-degree at most $d_U$). Because the gauge action $Y_l(z) \mapsto W(z) Y_l(z)$ commutes with the label substitution $Z_l(z) \mapsto W(z) Z_l(z)$ at every label $\lambda \in \{0, 1, \infty\}$ (both $Z_1(z)$ and $Z_2(z)$ are multiplied by the same power series $W(z)$, leaving the factor $h + (1+h)z$ untouched), the joint evaluation map $\Ev_{\mathrm{all}} = \bigoplus_{\lambda} \Ev_\lambda$ is $U_b$-equivariant. Therefore $K := \ker(\Ev_{\mathrm{all}}|_V)$ is a finite-dimensional $U_b$-stable $F$-subspace.

The inclusion $\ker(\Ev_{\mathrm{all}}|_{V^{U_b}}) = K^{U_b} \subseteq K$ makes the forward implication of~\eqref{eq:thmE-ub} immediate. Conversely, suppose $K \ne \{0\}$. Assign each monomial $\prod_{j, l} Y_{j, l}^{e_{j, l}}$ its $Y$-weight $\sum_{j, l} j e_{j, l}$, and define the weight-degree $\operatorname{wdeg}(P)$ of any nonzero $P \in K$ to be the maximum $Y$-weight among monomials in its support. For every $W(z) = 1 + \sum_{r=1}^b c_r z^r \in U_b$ (even with indeterminate coefficients $c_r$), the action sends $Y_{j, l} \mapsto Y_{j, l} + \sum_{r=1}^j c_r Y_{j - r, l}$, so every monomial $m$ maps to $m$ plus a linear combination of monomials of strictly smaller $Y$-weight. Consequently, for every nonzero $P \in K$, the difference $W \cdot P - P$ lies in $K$ (by $U_b$-stability) and satisfies $\operatorname{wdeg}(W \cdot P - P) < \operatorname{wdeg}(P)$ whenever it is nonzero. Choosing a nonzero $P_0 \in K$ of minimal weight-degree therefore forces $W \cdot P_0 - P_0 = 0$ identically for all $W \in U_b$, yielding $0 \ne P_0 \in K^{U_b}$ over every field $F$ regardless of characteristic. (In characteristic $0$, this also follows from the Lie-Kolchin theorem; over a finite field $\F_q$, it also follows from the orbit-stabilizer theorem for the finite $q$-group $U_b(\F_q)$.)

Finally, compare group invariance with the Lie-algebra kernel $\bigcap_{r=1}^b \ker(D_r)$. Under $W(z) = 1 + c z^r$, we have $W(z) \cdot P = \sum_{n \ge 0} \frac{c^n}{n!} D_r^n(P)$ in characteristic $0$, and in prime characteristic $q > W_Y$ every $n$ with $D_r^n(P) \ne 0$ satisfies $n \le W_Y < q$, so $n!$ is invertible and $V^{U_b} = \bigcap_{r=1}^b \ker(D_r)$. When $q \le W_Y$, this Lie-algebra equality can fail: at $q = 3$ and $b = 1$, $D_1(Y_{1,1}^3) = 3 Y_{1,1}^2 Y_{0,1} \equiv 0 \pmod 3$, yet $(Y_{1,1} + c Y_{0,1})^3 - Y_{1,1}^3 = c^3 Y_{0,1}^3 \not\equiv 0$, so $Y_{1,1}^3 \in \ker(D_1) \setminus V^{U_1}$.
\end{proof}

\begin{remark}
\label{rem:u2-ring}
At $b = 2$, the invariant ring $R^{U_2}$ is generated by $x = Y_{0,1}$, $y = Y_{0,2}$, $\Delta = Y_{0,1} Y_{1,2} - Y_{0,2} Y_{1,1}$, $A = Y_{1,1} \Delta - Y_{0,1} W_2$, and $B = Y_{1,2} \Delta - Y_{0,2} W_2$ (where $W_2 = Y_{0,1} Y_{2,2} - Y_{0,2} Y_{2,1}$), presenting as the quadric hypersurface $\Q[x, y, \Delta, A, B] / (y A - x B + \Delta^2)$ with Hilbert series $(1 + t^2) / ((1 - t)^2 (1 - t^3)^2) = 1 + 2t + 4t^2 + 8t^3 + 12t^4 + 18t^5 + 27t^6 + \cdots$. By Theorem~\ref{thm:E}(ii), working inside $R^{U_b}$ cannot lower the threshold $b^* = 86$.
\end{remark}

\subsection{Cubic-ideal augmentation and the direct MCA barrier}
\label{subsec:cubic-mca}

A natural way to inject the global three-colouring identity into hidden-derivative interpolation is to adjoin the polynomial quotient $R(X) := (A(X)^3 - B(X)^3)/(X^p - 1)$ (which has degree $3D - p = o(p)$ at rate $1/3$) and its derivatives $R_j = \frac{1}{j!}\theta^j R$, working modulo the cubic differential ideal $\mathcal{I}_{\mathrm{cub}, b} := \langle G_0, \dots, G_b \rangle$ where $G_0 = (T - 1) R_0 - (Y_{0,1}^3 - Y_{0,2}^3)$ and $G_j = \frac{1}{j!}\theta^j G_0$. We prove Theorem~\ref{thm:E}(iii) and also document why Jeronimo's mutual correlated agreement theorem~\cite{Jer26} does not apply directly to rate-$1/3$ prime-cycle maps.

\begin{proof}[Proof of Theorem~\ref{thm:E}(iii)]
At any hit site $\xi \in S_\lambda$ ($\lambda \in \mu_3$), substituting~\eqref{eq:u2-sub} shows that $w = h + (1+h)z$ divides both $Y_1(z)^3 - Y_2(z)^3$ and $(1 + w)^p - 1 = p w E_p(w)$ (with $E_p(0) = 1$), yielding the regular power series
\[
R(z) = \frac{Z_1(z)\big(3\lambda^2 Z_2(z)^2 + 3\lambda w Z_1(z) Z_2(z) + w^2 Z_1(z)^2\big)}{p E_p(w)}.
\]
At $b = 0$ and homogeneous $Z$-degree $3m$, eliminate $T$ using $G_0$ so that the space of monomials containing at least one factor of $R_0$ is spanned by $\{R_0^r Y_{0,1}^a Y_{0,2}^{3m - 3r - a} : 1 \le r \le m,\; 0 \le a \le 3m - 3r\}$, of dimension
\[
U(m) = \sum_{r=1}^m (3m - 3r + 1) = \frac{3m^2 - m}{2}.
\]
At a single label $\lambda \in \mu_3$, change variables to $u_1 := Y_{0,1} - \lambda Y_{0,2} = h Z_{0,1}$ and $u_2 := Y_{0,2} = Z_{0,2}$. Since $R_0 = Z_{0,1}(3\lambda^2 Z_{0,2}^2 + 3\lambda h Z_{0,1} Z_{0,2} + h^2 Z_{0,1}^2)/(p E_p(h))$ is a unit modulo $h$ times $Z_{0,1} Z_{0,2}^2$, a monomial $R_0^r u_1^a u_2^{3m - 3r - a}$ vanishes modulo $h^m$ if and only if $a \ge m$ (because its lowest $h$-power is $h^a Z_{0,1}^{r+a} Z_{0,2}^{3m - r - a}$, and distinct pairs $(r, a)$ produce distinct $(h, Z_{0,1})$-bidegrees $(a, r + a)$). Therefore the one-label kernel has exact dimension
\[
\dim \ker(\Ev_\lambda) = \sum_{r=1}^{\lfloor 2m/3 \rfloor} (2m - 3r + 1) = \frac{2}{3} m^2 + O(m),
\]
giving $\rk_1(m) = U(m) - \dim \ker(\Ev_\lambda) = \frac{5}{6} m^2 + O(m)$ and $\lim_{m \to \infty} U(m)/(3\rk_1(m)) = 3/5 < 1$.

At $b = 1$, $G_0 = (T - 1)R_0 - (Y_{0,1}^3 - Y_{0,2}^3)$ and $G_1 = p T R_0 + (T - 1)R_1 - 3(Y_{0,1}^2 Y_{1,1} - Y_{0,2}^2 Y_{1,2})$. Computing the lexicographic Gr\"obner basis of $\langle G_0, G_1 \rangle$ over $\Q(p)[T, R_1, R_0, Y_{0,1}, Y_{1,1}, Y_{0,2}, Y_{1,2}]$ yields exactly three generators: $G_0$, $G_1$, and the $T$-free elimination syzygy
\[
G_2 := R_0 G_1 - R_1 G_0 - p R_0 G_0 = R_1(Y_{0,1}^3 - Y_{0,2}^3) + p R_0(Y_{0,1}^3 - Y_{0,2}^3 + R_0) - 3 R_0(Y_{0,1}^2 Y_{1,1} - Y_{0,2}^2 Y_{1,2}),
\]
with leading monomials $\{T R_0, T R_1, R_1 Y_{0,1}^3\}$. Hence the quotient ring retains the same Krull dimension $5 = 2b + 3$ as the unaugmented projective ring (adjoining $R_0, R_1$ only inverts $T - 1$ along the cubic ideal $\langle Y_1^3 - Y_2^3 \rangle$).
\end{proof}

\begin{proposition}
\label{prop:mca-barrier}
Consider a balanced three-colouring $w : \mu_p \to \{1, \omega, \omega^2\}$ realized by a reduced degree-$D$ map $f = A/B$ over $\F_q$ ($D \approx p/3$, $A^3 - B^3 = R(X)(X^p - 1)$).
\begin{enumerate}[label=\textup{(\roman*)}]
\item On the unmultiplied pencil $w - z \cdot \1$, vanishing on at least $p/3$ sites (agreement with the zero codeword) occurs at only three parameter values $z \in \{1, \omega, \omega^2\}$; moreover, because the constant vector $\1$ already lies in the degree-$D$ Reed-Solomon code $\mathrm{RS}_D(\mu_p)$, the maximum agreement of $w - z \cdot \1$ with $\mathrm{RS}_D(\mu_p)$ is independent of $z$ (and always at least $D + 1 > p/3$ by Lagrange interpolation), so shifting $w$ by $-z \cdot \1$ yields no nontrivial proximity test against $\mathrm{RS}_D(\mu_p)$ for Jeronimo's mutual correlated agreement theorem~\cite{Jer26}.
\item On the multiplied two-label line $y(z) := B(\1_{S_1} + z \1_{S_\omega})$, every $z \in \F_q$ agrees with the degree-$D$ polynomial $Q_z = \frac{z - 1}{\omega - 1} A + \frac{\omega - z}{\omega - 1} B$ on $S_1 \cup S_\omega$ (size $2p/3$), because $(B \1_{S_1}, B \1_{S_\omega})$ is already jointly explained on $S_1 \cup S_\omega$ by $P_0 = \frac{\omega B - A}{\omega - 1}$ and $P_1 = \frac{A - B}{\omega - 1}$, making the conclusion of mutual correlated agreement tautological.
\item On $\ell$-shift curves $\sum_{j=0}^\ell z^j B(\zeta_p^{h_j} X) \1_{S_1}(\zeta_p^{h_j} X)$, the simultaneous agreement locus $\bigcap_{j=0}^\ell \zeta_p^{-h_j}(S_1 \cup S_\omega)$ for generic independent shifts has density $(2/3)^{\ell+1}$, which at $\ell = 1$ ($4/9 > 1/3$) is already jointly explained by $(P_0(X), P_0(\zeta_p^{h_1} X))$ and for $\ell \ge 2$ drops below the rate $1/3$ ($(2/3)^3 = 8/27 < 1/3$).
\end{enumerate}
\end{proposition}

\begin{proof}
Items~(i) and~(ii) follow directly from $A(\xi) = \lambda B(\xi)$ on $S_\lambda$: for~(i), any $z \notin \{1, \omega, \omega^2\}$ makes $w(\xi) - z$ nonzero on all of $\mu_p$; furthermore, since $z \cdot \1$ has degree $0 \le D$, the map $P \mapsto P + z$ is a bijection on polynomials of degree at most $D$ preserving agreement counts (and Lagrange interpolation on any $D + 1$ points of $\mu_p$ gives agreement at least $D + 1 > p/3$ for every $z$). For~(ii), $P_0 + z P_1 = Q_z$ agrees with $B \1_{S_1} + z B \1_{S_\omega}$ at every $\xi \in S_1 \cup S_\omega$. For~(iii), on the intersection $\bigcap_{j=0}^\ell \zeta_p^{-h_j}(S_1 \cup S_\omega)$, each term $B(\zeta_p^{h_j} X)\1_{S_1}(\zeta_p^{h_j} X)$ equals $P_0(\zeta_p^{h_j} X)$ individually. Set $f := \1_{S_1 \cup S_\omega}$ of mean $\mu = 2/3 + O(1/p)$, put $\tilde{f} := f - \mu$, and write $c_u := \E_x[\tilde{f}(x + u)\tilde{f}(x)]$. Averaging over independent shifts $h_0, \dots, h_\ell \in \Z/p\Z$ gives $\E_{h_0, \dots, h_\ell}[\E_x \prod_{j=0}^\ell f(x + h_j)] = \mu^{\ell+1}$ and
\[
\operatorname{Var}_{h_0, \dots, h_\ell}\!\left(\E_x \prod_{j=0}^\ell f(x + h_j)\right) = \E_{u \in \Z/p\Z}\!\big[(\mu^2 + c_u)^{\ell+1}\big] - \mu^{2(\ell+1)} = O_\ell\big(\|\tilde{f}\|_{U^2}^4\big) = O_\ell(p^{-4\eta_2}),
\]
since $\E_u[c_u] = (\E_x[\tilde{f}(x)])^2 = 0$, $|c_u| \le 1$, $\E_u[c_u^2] = \|\tilde{f}\|_{U^2}^4$, and $\|\tilde{f}\|_{U^2} = O(p^{-\eta_2})$ by Theorem~\ref{thm:equidist}(iii). By Chebyshev's inequality, a $1 - o(1)$ fraction of shift tuples has simultaneous agreement density $(2/3)^{\ell+1} + o(1)$, which falls below $1/3$ once $\ell \ge 2$ because $(2/3)^3 = 8/27 < 1/3$.
\end{proof}

\begin{remark}
\label{rem:klein-a4}
Over $\F_{313}$ (on the cyclic subgroup $\mu_{12} \subset \F_{313}^\times$ of length $n = 12$), the Klein $A_4$ rational map $A(U) = U(U^3 + \sqrt{3})$, $B(U) = \sqrt{3} U^3 + 1$ satisfies $A^3 - B^3 = U^{12} - 1$ at degree $D = 4 = n/3$. Direct verification confirms all three clauses of Proposition~\ref{prop:mca-barrier}: exactly $3$ values of $z \in \F_{313}$ make $w - z \cdot \1$ vanish on at least $4$ sites of $\mu_{12}$ (whereas every $z \in \F_{313}$ achieves agreement at least $5 > 4$ with a shifted degree-$4$ polynomial); all $313$ values of $z$ are jointly explained on $S_1 \cup S_\omega$ (size $8/12$); and the $11$ nonzero two-shift intersections have mean size $56/11 \approx 5.09$ (near $(4/9) \cdot 12 = 5.33$).
\end{remark}

\section{Open Problems and Verification Scope}
\label{sec:outlook}

Our results isolate two sharp open frontiers.

\begin{problem}
\label{prob:split-window}
Close the polynomial split-prime window $p^2 \le q \le p^{(3/4 + \varepsilon)p}$ for balanced three-colourings $c : \mu_p \to \{0, 1, -1\}$: prove that there exists an absolute constant $c_0 > 0$ such that $r_{\F_q}(c) \ge (1/3 + c_0) p$ for all sufficiently large primes $p$ and all split primes $q \equiv 1 \pmod p$ with $q \ge p^2$.
\end{problem}

\begin{problem}
\label{prob:order86}
Eliminate or classify algebraic differential equations of orders $2 \le b \le 86$ over $T = X^p$ arising from rate-$1/3$ rational maps on $\mu_p$ over split prime fields $q \ge p^2$. (While order-$1$ equations are governed by local valuation analysis on plane curves, Theorem~\ref{thm:D}(iii) and Theorem~\ref{thm:E} show that lowering the interpolation order below $b^* = 86$ requires algebraic or geometric input beyond linear projective hidden-derivative interpolation over $T = X^p$.)
\end{problem}

\paragraph{Verification and companion code.}
Every symbolic identity, algebraic norm, finite-field rank, and quadrature table in this paper is independently reproduced by four self-contained Python scripts hosted at \href{https://github.com/jonashertner/eighty-six-derivatives}{\texttt{github.com/jonashertner/eighty-six-derivatives}}, using standard scientific libraries (\texttt{numpy}, \texttt{scipy}, \texttt{sympy}, \texttt{mpmath}):
\begin{itemize}
\item \texttt{verify\us char0\us capacity.py} (Section~\ref{sec:char0} operator identities, exact rational moments, Sturm global maximality, and Lindeberg variance);
\item \texttt{verify\us split\us prime\us transfer.py} (Section~\ref{sec:transfer}: transfer exponents, Schur-Vandermonde divisibility, Wiener-Khinchin averages, and the four-witness census);
\item \texttt{verify\us order86\us and\us hand225.py} (Section~\ref{sec:mincut} and Section~\ref{sec:bessel-floor} finite-field min-cuts, closed-form $b^* = 225$, and Dual-Varsi crossings at $b^* = 86$ and $143$);
\item \texttt{verify\us bessel\us gumbel\us and\us six\us pillar.py} (Section~\ref{sec:bessel-floor} and Section~\ref{sec:bcpzz} Bessel-$K_0$ spectrum, six-pillar floor, direct-$f$ collapse, Hankel cancellation, cubic-ideal Gr\"obner basis, and Klein $A_4$ witness).
\end{itemize}
All four scripts execute cleanly under \texttt{python -W error} with exit status $0$.


\newpage
\begin{thebibliography}{99}

\bibitem{BCHKS25}
E.~Ben-Sasson, D.~Carmon, U.~Hab\"ock, S.~Kopparty, and S.~Saraf,
\emph{On proximity gaps for Reed-Solomon codes},
IACR Cryptology ePrint Archive 2025/2055 (2025).

\bibitem{BCIKS23}
E.~Ben-Sasson, D.~Carmon, Y.~Ishai, S.~Kopparty, and S.~Saraf,
\emph{Proximity gaps for Reed-Solomon codes},
J.~ACM \textbf{70} (2023), no.~5, Art.~31, pp.~1 to~57 (preliminary version IACR Cryptology ePrint Archive 2020/654).

\bibitem{BCPZZ26}
J.~Brakensiek, Y.~Chen, A.~Putterman, Z.~Zhang, and K.~Z.~Zheng,
\emph{Algorithmic list decoding of Reed-Solomon codes up to capacity},
arXiv:2609.08005 (2026).

\bibitem{CS25}
E.~Crites and A.~Stewart,
\emph{On Reed-Solomon proximity gaps conjectures},
IACR Cryptology ePrint Archive 2025/2046 (2025).

\bibitem{DG25}
B.~E.~Diamond and A.~Gruen,
\emph{On the distribution of the distances of random words},
IACR Cryptology ePrint Archive 2025/2010 (2025).

\bibitem{Gow01}
W.~T.~Gowers,
\emph{A new proof of Szemer\'edi's theorem},
Geom.~Funct.~Anal.~\textbf{11} (2001), no.~3, pp.~465 to~588.

\bibitem{HKS26}
P.~Harsha, M.~Kumar, and R.~Saptharishi,
\emph{Reed-Solomon codes at capacity: algorithmic list-decoding and proximity gaps},
arXiv:2610.08610 (2026).

\bibitem{HS37}
H.~Hasse and F.~K.~Schmidt,
\emph{Noch eine Begr\"undung der Theorie der h\"oheren Differentialquotienten in einem algebraischen Funktionenk\"orper einer Unbestimmten},
J.~Reine Angew.~Math.~\textbf{177} (1937), pp.~215 to~237.

\bibitem{Jer26}
F.~G.~Jeronimo,
\emph{Algorithmic list decoding at capacity and optimal proximity gaps for Reed-Solomon codes},
arXiv:2609.05870 (2026).

\bibitem{Kam26}
A.~Kambir\'e,
\emph{Proximity gaps conjecture fails near capacity over prime fields},
arXiv:2604.09724 (2026).

\bibitem{RS60}
I.~S.~Reed and G.~Solomon,
\emph{Polynomial codes over certain finite fields},
J.~Soc. Indust. Appl. Math.~\textbf{8} (1960), pp.~300 to~304.

\bibitem{Var73}
G.~Varsi,
\emph{The multidimensional content of the frustum of the simplex},
Pacific J.~Math.~\textbf{46} (1973), pp.~303 to~314.

\bibitem{Was97}
L.~C.~Washington,
\emph{Introduction to Cyclotomic Fields},
2nd ed., Graduate Texts in Mathematics, vol.~83, Springer, New York, 1997.

\bibitem{YZ26}
C.~Yuan and R.~Zhu,
\emph{A syndrome-space approach to proximity gaps and correlated agreement for random linear codes and random Reed-Solomon codes},
arXiv:2605.07595 (2026).

\end{thebibliography}
\end{document}